\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.12in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{25,58,92}
\usepackage[bookmarksnumbered=true,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={David Ganz},pdftitle={Group isomorphism in SPP. Solvable groups, permutation groups and their quotients}]{hyperref}
\usepackage{fancyhdr}
\newtheorem{result}{Theorem}

\newtheorem{claim}{Proposition}[section]
\newtheorem{fact}[claim]{Lemma}
\newtheorem{consequence}[claim]{Corollary}
\newcommand{\spp}{\mathrm{SPP}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\GL}{\operatorname{GL}}
\newcommand{\gap}{\mathrm{GapP}}
\DeclareMathOperator{\Rad}{Rad}
\title{Group isomorphism in SPP\\[3pt]\large Solvable groups, permutation groups and their quotients}
\author{David Ganz}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Given generators for two finite permutation groups and for a normal subgroup of each, we construct an integer gap equal to one if their quotients are abstractly isomorphic and zero otherwise. The input degrees can differ. A functorial action on small-index maximal subgroups of socle components represents every comparison modulo the solvable radical. Prescribing the maps on all derived layers of the radical at once leaves solvable ambiguity groups in a sequence of affine lifting problems. We select the layer maps by exact signed counts in products of general linear groups. We also give a proof of the SPP bound for isomorphism of solvable groups with unique black-box encodings, without a bound on prime divisors or an order input. This argument tests extension relations and addresses a gap in a previous derived-factor argument. For large primes it uses Hall subgroups, Lie rings and comparisons of finite abelian groups equipped with multilinear data.
\end{abstract}
\smallskip
\noindent\textbf{Keywords.} Abstract group isomorphism, permutation groups, solvable radical, counting complexity, black-box groups, normalizers.

{\small\tableofcontents}

\section{Introduction}
The same abstract group can act on quite different sets. Even the regular action of a cyclic group of prime order and its disjoint union with a fixed point illustrate the difference between recognizing an abstract isomorphism and transporting a supplied action. The distinction becomes more serious for groups given as quotients. A list of permutations of degree $n$ can represent a group of order $n!$, and the quotient by a subgroup supplied by generators has no specified faithful action of its own.

Das~\cite[Section 2.6]{Das} records the question whether abstract isomorphism of permutation groups given by generators, called \emph{PERM-ISO} there, is in $\spp$. The obstacle he identifies is the lack of a small domain for the isomorphisms. In the setting of graph isomorphism, Arvind and Kurur~\cite{AK} obtain an exact counting bound by recovering permutation subgroups from membership predicates. An abstract isomorphism of permutation groups need have no realization by a relabeling of the given points. Our first step is to change the points. The action on the new points represents the quotient by the solvable radical. The remaining coordinates of a comparison are maps on additive groups and solutions of explicitly presented extension problems.

\subsection{Statements}
Write $[P]$ for the indicator of a proposition $P$. We use $\spp$ in the sense of Fenner, Fortnow and Kurtz~\cite{FFK}. A language belongs to $\spp$ if its indicator is in $\gap$. Equivalently there is a polynomial $w$ and a deterministic polynomial-time sign $\sigma$ taking values in $\{-1,0,1\}$ such that
\[
       [x\in L]=\sum_{u\in\{0,1\}^{w(|x|)}}\sigma(x,u).
\]
Cancellation in this equality takes place over the integers. There is no additional order or witness count input.

A \emph{permutation section} is specified by two lists of permutations on an explicitly charged domain, generating $H$ and $K$ with $K\trianglelefteq H$. It represents $H/K$. The comparison problem for two sections allows different lists, domains, degrees and kernels.

\begin{result}[Permutation sections]\label{mainperm}
Abstract isomorphism of permutation sections is in $\spp$. Invalid presentations are rejected. In particular $\mathrm{PERM\text{-}ISO}\in\spp$.
\end{result}

We give a more general promise result. A comparison is an isomorphism $f:G\longrightarrow G'$ encoded by images of the ordered generators. An additional predicate on genuine comparisons is a \emph{coset test} if its positive set is empty or $fD$ for some $D\le\Aut(G)$. Our convention is that $fD$ consists of maps $f\circ d$ with $d\in D$. The predicate can itself have an exact signed bit, with fixed polynomial witness and time bounds. For instance, requiring prescribed images of specified elements or subgroups gives such a test when those requirements can be checked. The test need only work on genuine comparisons. No $f$ or generators of $D$ are supplied.

In the black-box model an element has a unique padded encoding of polynomially bounded length. Charge this bound and the generating lists. Multiplication and inversion take polynomial time, or the bound is relative to those operations given as oracles. On valid generator lists we work in the subgroup they generate. Its ambient group may be different on the two sides. Identity encodings can be obtained from nonempty lists. An empty list may instead be replaced by a formal trivial group, with identity given when ambient operations on it are needed. Take all resource bounds with respect to the original input, retaining its length by padding smaller problems.

\begin{result}[Comparisons with supplied quotient data]\label{mainlift}
Theorem~\ref{mainperm} admits an additional coset test, with an exact signed bit for nonemptiness on the promise. More generally, let each uniquely encoded group have a homomorphism to a permutation section specified by its values on the given generators. Suppose the kernel is solvable and each of its prime divisors is bounded by a fixed polynomial in the input length. Then the same conclusion holds. Neither evaluation of the given homomorphism on other elements nor preservation of its kernel by the comparisons is required.
\end{result}

\begin{result}[Solvable groups]\label{mainsolv}
For valid generator lists of two uniquely encoded finite groups, the predicate that the generated groups are both solvable and abstractly isomorphic has an exact signed bit. No orders or bounds on the prime divisors are required. If valid input lists can be recognized in polynomial time, this gives an $\spp$ language for the given family.
\end{result}

Theorem~\ref{mainsolv} treats isomorphism itself. Its large-prime argument exploits the specific structure of the comparison conditions. It does not assert the analogous result with an arbitrary extra test. A description of arbitrary multiplication circuits is also outside the assertions about total languages. All promises on the operations are separate from the solvability test.

\subsection{Relation to earlier work}
The history of the solvable problem requires some care. Arvind and Vinodchandran~\cite{AV} studied black-box problems and gave a randomized bound with an $\spp$ oracle for solvable isomorphism. Vinodchandran~\cite{VinThesis,Vin} stated the $\spp$ inclusion. We give an independent proof of that inclusion. The specific issue with the earlier argument is explained below, with references to the author-hosted versions. It concerns isomorphism, and is independent of the later permutation subgroup algorithm of Arvind and Kurur.

The variables in our signed sums have classical encodings. Quantum algorithms for solvable group order and related tasks have been studied since Watrous~\cite{Watrous}. Recent preprints report fixed-gate algorithms for coordinate problems in solvable groups~\cite{Goel} and quantum computation of the solvable radical for black-box groups~\cite{HS}. Their statements concern different computational models and outputs. We do not assume either result. Our task is to produce an exact integer gap for an abstract comparison, allowing all admissible identifications of kernels and quotients.

The group-extension perspective is central to the algorithms of Grochow and Qiao~\cite{GQ}. They separate compatibility of actions from equivalence of extension data. We use compact presentations to impose both constraints on large groups without enumerating the quotient or its cochains. The complexity measure here is polynomial in the description length per signed branch. An algorithm polynomial in a Cayley table can use exponential time on the groups considered here. Conversely, an exact gap makes no deterministic polynomial-time claim for the table model.

The two selection principles in our argument have different outputs. Alternating sums over chains of explicitly coded subgroups return specified generators in solvable and permutation groups. For the general linear groups that act on radical layers, the output needed is only a bit. We use a weighted version of the normal-chain matching of Steinberg~\cite[Proposition 3.1]{Steinberg}, followed by an integer normalization. In particular, we never assume a general constructive algorithm for finding a tested matrix subgroup. The matrix argument is also relevant to the companion work~\cite{TI}. We give all the versions required here, including the joint mixed-characteristic calculation, to make the group results independently checkable.

\subsection{Why derived factors alone do not work}
Write $G^{(0)}=G$ and $G^{(i+1)}=[G^{(i)},G^{(i)}]$. Matching the groups
\[
         G^{(i)}/G^{(i+1)}
\]
for every $i$ is necessary for an isomorphism. The converse used in the author manuscripts of~\cite[proof of Corollary 5.4, p.~18]{AV} and~\cite[pp.~5 and 16, proof of Theorem 4.8]{Vin} fails. These locators refer to the versions linked in the bibliography. We make no claim about identical pagination or wording across versions.

\textbf{Within the original model.} Use the group family
\[
 B_m=D_8\times Q_8\times C_2^m
\]
with ordinary unique coordinates. The ambient order is $64\cdot2^m$ and the operations have polynomial cost. Supply generating lists of the two embedded order-eight factors. The derived subgroup of each is its order-two center and the quotient is $C_2^2$. Both conjugation actions on that center are trivial. Yet the dihedral group has four reflections and one central involution, while the quaternion group has only its central involution. This is an infinite family of valid inputs even with the same ambient group and a known ambient order. Comparing the correct lists of factor types would give a false positive even with perfect subroutines.

\textbf{Odd order and equal element-order statistics.} Fix an odd prime $p$ and set $V=\mathbb F_p^4$. Take alternating forms $\omega$ of ranks two and four, obtained respectively from one and two standard alternating planes and a zero summand as needed. Define multiplication on $V\times\mathbb F_p$ by
\[
 (v,z)(w,t)=(v+w,z+t+\tfrac12\omega(v,w)).
\]
Bilinearity gives associativity and the commutator has last coordinate $\omega(v,w)$. Both derived subgroups are the last coordinate, both abelianizations are $V$, and both actions are trivial. Every nonidentity element has order $p$ since the power rule is repeated addition. The center is $\operatorname{rad}(\omega)\times\mathbb F_p$, of order $p^3$ in one group and $p$ in the other. Thus even augmenting the test by all element-order counts and the induced actions would fail.

\textbf{Split extensions.} Let $V=\mathbb F_{11}^2$ and take an element $\lambda$ of order five in $\mathbb F_{11}^\times$. Form $V\rtimes C_5$ with generator acting respectively by $\lambda I$ and $\operatorname{diag}(\lambda,\lambda^2)$. In each case the difference from the identity is invertible, so the commutator group is $V$. An isomorphism would identify the actions up to conjugation and an automorphism of the cyclic quotient. No nonidentity power of the second action is scalar. Thus even when splitting is guaranteed the action must be checked.

A separate convention matters even before comparing groups. The exponent ranges for a unique product representation along a series use relative orders. In the notation of~\cite[Definition 2.7 and Lemma 2.9]{Vin}, reading the indicated orders as ordinary element orders does not work for $Q_8$. A generating list needs two elements of order four, giving at least sixteen exponent tuples. Along $Q_8>\langle j\rangle>\langle -1\rangle>1$, the letters $i,j,-1$ have relative orders $2,2,2$. Fixing these ranges restores the coordinates. The isomorphism test still needs the relations between layers.

\subsection{Organization and dependence of the proofs}
Section~\ref{sel} gives the signed selectors. Sections~\ref{domain} and~\ref{layers} prove Theorems~\ref{mainperm} and~\ref{mainlift} using the small-prime part of the following additive assertion. Sections~\ref{hall} and~\ref{lie} prove Theorem~\ref{mainsolv} using both parts. We defer their common linear algebra to the second part of the paper.

\begin{result}[Additive comparisons]\label{additive}
Charge the full binary cyclic descriptions of all finite abelian groups. Use ordered lists of such groups, with all changes of coordinates acting separately on the named groups.
\begin{enumerate}
\item When all prime divisors are polynomially bounded, nonemptiness of an arbitrary coset test on the product of their automorphism groups has an exact signed bit.
\item For arbitrary prime $p$ given in binary, take two lists of finite abelian $p$-groups with corresponding specified elements, homomorphisms and biadditive maps. The existence of simultaneous additive isomorphisms preserving all this data has an exact signed bit.
\end{enumerate}
For the second assertion the tables are explicit on cyclic generators. No bound on the size of $p$ other than its encoding is imposed.
\end{result}

The linear calculation uses only group-independent signed arithmetic, the selectors in Section~\ref{sel}, and basic linear algebra. In particular it makes no isomorphism query to Theorems~\ref{mainperm}--\ref{mainsolv}. We state its field version in Section~\ref{field}. The prime-index counts in Sections~\ref{codes} and~\ref{normalizer} are built before any normalization. Section~\ref{integer} effects the integer correction. Section~\ref{primary} completes Theorem~\ref{additive}.

\section{Signed transcripts and selectors}\label{sel}
\subsection{Available data}

Let $b$ bound the injectively padded element length, and let $n$ include this bound and the length of the input lists. A signed sum is the sum of signs in $\{-1,0,1\}$ over a fixed polynomial-length string with deterministic polynomial-time verification relative to the given operations. Unused positions are forced to zero. A bit is available if one such sum is its value.

For a polynomial-time computation making adaptive calls to a fixed available bit predicate $F$, guess the successive answers $a_i$ and form the product of independent signed factors
\[
 \prod_i \left(a_i F(q_i)+(1-a_i)(1-F(q_i))\right).
\]
Here $q_i$ is determined by the previous answers, the input and any outer witness. The verifier for $1-F$ uses a disjoint singleton of sign one and a copy of the negated verifier. Multiply also by the outer sign. For a fixed transcript with a first wrong answer, that factor sums to zero even when a later query is outside its promise. Private witnesses of one factor must not be used to construct another query. A computation with at most $m(n)$ queries of length at most $q(n)$ and witness bound $w$ for the fixed predicate uses at most $m(n)(1+w(q(n)))$ extra witness positions up to transcript and padding overhead. One may take monotone bounds and force canonical padding on all calls. This is polynomial without a bound on the \emph{number} of adaptive stages beyond $m(n)$. It does require control of the number of times the entire predicate is substituted into a new one. See also~\cite{FFK}.

We also call a polynomial-length string \emph{available} when its padded bits are available, including length information. We use a canonical representation of each candidate. For example, a list is encoded by its length, its entries and zero padding. If an inner signed filter on candidate strings has total one at exactly one string and zero at all others, filtering on a specified bit of the candidate gives that bit. No witness at the inner level can be reused to distinguish two contributions with opposite signs.

We use sums over polynomial-bit indices, independent products of polynomially many gaps and multiplication by explicit signed integers of polynomial bit length. The last operation uses a binary tag strictly smaller than the absolute value and the stated sign. A guessed factorization is always \emph{complete} and sorted, with positive multiplicities. Verify the product, strict ordering, and primality by~\cite{AKS}. Thus existence and uniqueness supply available data without assuming deterministic polynomial-time factorization. A similar convention will be used for polynomials.

\subsection{Solvability and the preferred series}

\begin{claim}\label{coordinates} Given valid generators of a subgroup $D$ of an arbitrary finite uniquely encoded group, solvability of $D$ is an available bit. On solvable inputs one obtains preferred prime series, membership in generated subgroups and coordinates. No ambient order or recognition of arbitrary ambient strings is required on valid generator inputs.

\end{claim}
\textbf{Proof.} Handle an empty list as the trivial group. For nonempty lists the identity is available from a generator. Require all proposed series elements to be evaluated outputs of a polynomial-size shared straight-line program in the generators. Give binary powering a fixed expansion or instruction convention. No ambient word with an unverified source is needed.

A candidate consists of a sequence $a_0,\ldots,a_{t-1}$ and primes $r_0,\ldots,r_{t-1}$ with $t\le b$ and $r_i\le 2^b$. Put $D_i=\langle a_j:j\ge i\rangle$. Let $W_i(x)$ count ordered products of the suffix letters with exponents in $[0,r_j)$ evaluating to $x$. Each is a polynomial-size witness count. For each $i$ impose the independent factor
\[
 W_{i+1}(a_i^{r_i})\bigl(1-W_{i+1}(a_i)\bigr)
 \prod_{j>i} W_{i+1}(a_i a_j a_i^{-1}).
\]
Multiply also by $W_0(x)$ for each input generator $x$. Verify primality separately. The empty suffix is exact. If the deeper suffix has unique coordinates, conjugation into its subgroup is onto by finiteness. The power and nonmembership tests then give index exactly $r_i$, proving the next unique normal form. Thus a first failure from the bottom has factor zero. Earlier factors need not be bits on this candidate. Their values cannot restore a nonzero contribution. Successful candidates are subnormal prime cyclic series of the \textbf{whole} generated group by provenance and input-generator containment. In particular they imply solvability.

To show how one surviving candidate is distinguished, first fix a successful series temporarily. Read any group word by its unique digit vector. In the subgroup $D_i$ the $i$-th digit is a homomorphism into $\mathbb Z/r_i$ with kernel $D_{i+1}$. In particular right multiplication by an element of $D_i$ preserves the earlier prefix and adds digit $i$, by removing that prefix on the left. No deeper tail is assumed normal in $D$.

For a generated subgroup $S$ start an empty pivot list. Sift each generator by stripping its leading digit on the left by a corresponding pivot row. If a pivot is missing, normalize the leading digit of the remainder to one by powering and insert the row. Also sift powers of pivot rows at their relative primes and conjugates of later rows by earlier rows, starting in the later tail. These elements lie there because the next tail is normal in the current one. Restart on insertion. Every new row is in $S$, and there are at most $b$ insertions. At termination the same prime-extension proof shows that the rows give their own unique normal forms. Every original generator sifted, so the rows generate exactly $S$. This checks membership without consulting any preferred-series algorithm for $S$.

Now replay a prescribed construction. In each derived group start from generator commutators, retain only entries enlarging the subgroup, and queue retained entries for conjugation by the generators and their inverses. The resulting subgroup is normal with abelian quotient and equals the derived group. With a fixed scan order there are at most $b$ insertions per derived group and at most $b$ strict steps. In reverse order enlarge each derived tail by the corresponding ordered generators, skipping redundant ones. Every intermediate subgroup containing the next derived group is normal in that layer. Given an element of ordinary order $m$, divide $m$ by prime factors while the resulting power belongs to the current subgroup. The final number is its relative order because the allowed exponents are precisely its multiples. Use a fixed increasing scan of the prime divisors. Ordinary order and sorted factorization have a unique certificate by powering, checking nonidentity at each single-prime division and deterministic primality testing~\cite{AKS}. Refine a cyclic enlargement of relative order $m'$ by adjoining successive powers with exponents $m'/r_1,m'/(r_1r_2),\ldots,1$ in fixed factor order.

The replay uses only group operations and true membership and order answers. Its output is independent of the temporary series. Record only the prescribed construction words, excluding all internal words used to answer membership questions. Require literal equality of this recorded program, its outputs and their prime indices with the guess. Shared operand indices keep the size polynomial even if fully expanding the words would cause exponential growth. A successful series has a polynomial replay because the sifting routine uses that series directly. A bad series already has an independent zero factor. Thus on solvable inputs precisely the prescribed series contributes one. On nonsolvable inputs no series contributes. Filters on the chosen series give its bits on solvable inputs. Membership of a supplied element in the generated group can be tested by comparing its string with the unique evaluated normal word, without using the supplied element in group operations. $\square$

\subsection{Canonical cosets and the shared ambient model}

For $S\le D$ use its pivot positions, those $i$ for which $S\cap D_i$ has nonzero image in $D_i/D_{i+1}$. Normalize a row at each pivot and clear its later pivot digits by right multiplication, in increasing order. Two possible rows would first differ at a nonpivot, giving an element of $S$ with that leading position on taking their ratio. This is impossible. The verification by power and conjugation tests in the proof of Proposition~\ref{coordinates} thus yields one code per subgroup if one also requires all later pivot digits of each row to vanish. Right clearing likewise picks one element per coset $xS$.

For a test of an empty set or a coset $X$ in solvable $D$, choose $v$ by the unique digit vector of a member of $D$ and test $v\in X$. Guess a strict chain
\[
 S_0<\cdots<S_j\le v^{-1}X
\]
of coded subgroups. Require $v$ cleared at the pivots of $S_0$, test the last inclusion on the generators, and use sign $(-1)^j$. Since $v^{-1}X$ is a subgroup independent of $v\in X$, adjoining or deleting this maximum cancels every chain except the singleton maximum with its unique cleared representative. This cancellation survives a filter on the initial pair. It works for the generated group even in a larger nonsolvable ambient group. Choosing $v$ and all rows by digits also ensures that the test on $X$ is used only inside its domain. The description in terms of guessing elements may equivalently be implemented by this digit convention throughout.

\begin{fact}[Chain selector]\label{chain}
Suppose subgroups of an ambient group have unique short verifiable codes with available generators, containment and coset reduction. Suppose reduction chooses exactly one element per set $vS$ and equality of the ambient encodings is effective. Then the preceding signed sum gives a representative, a subgroup code and the nonemptiness bit for every tested coset. It suffices to have available checks for these operations and a polynomial bound on the logarithm of the group order.
\end{fact}
\begin{proof}
Each strict inclusion at least doubles the order. In the preceding argument the last term lies in $v^{-1}X$ exactly when its generators do, provided $v\in X$. For a nonempty coset the terminal group $v^{-1}X$ is independent of $v$. Appending or removing it leaves the first candidate and $v$ unchanged until only the singleton maximum remains. Multiplying by available bits for all checks is justified by the transcript rule, also when later checks use data defined only for a valid candidate. For a direct bit construction, first test nonemptiness. Output zero-padded null data in the empty case.
\end{proof}

\paragraph{The common ambient model.}

\begin{consequence}\label{ambient} In a common uniquely encoded ambient group, given valid lists for two solvable subgroups $H,K$, the following have signed decision bits.

\begin{itemize}
\item Nontrivial intersection and every polynomial-time predicate of $|H\cap K|$.
\item Group factorization, coset intersection and double coset membership.
\item Nonemptiness of the intersection of a polynomial number of translates of given solvable subgroups, with recovery of a representative on positive inputs.

\end{itemize}
\end{consequence}
For the first assertion test membership in $K$ inside $H$ and read the order as the product of the selected pivot primes. For membership $g\in HxK$ test
\[
 Y=\{h\in H:x^{-1}h^{-1}g\in K\}.
\]
If $h_0\in Y$ then $Y=h_0(H\cap xKx^{-1})$. Take $x=1$ for factorization. For an intersection of translates, convert each to a left translate and parametrize by the first one. At any solution the others impose membership in a coset of the intersection of the corresponding subgroups. All tests use Proposition~\ref{coordinates} and the single signed chain above. None requires solvability of $\langle H,K\rangle$ or knowledge of the ambient order. This gives the exact $\mathrm{SPP}$ bound in the settings of Theorems 4.10--4.11, manuscript p. 17~\cite{Vin}. It does not imply a separation of counting classes.

\subsection{Presentations in the generators}

The relative-power relations and the relations expressing conjugates of later letters by earlier ones in the later tail present the group. In the abstract presentation each tail has order at most the product of its indicated indices by descending induction. Conjugation into a finite tail gives equality, and the relative power relation bounds the next index. The presented group maps onto the actual group of exactly that order. This also proves exactness for each tail. Killing a derived tail gives the quotient presentation, with unique coordinates obtained by truncation. Abelianizing a block after killing its deeper tail gives an integer presentation of the relevant derived factor. Smith reduction with transformations~\cite{KB} gives cyclic coordinates on polynomial-bit matrices.

More generally, an arbitrary abelian group generated in the black box is given cyclic coordinates by the same computation. The exponents of the ordered power relations form a triangular integer presentation after abelianization. Retain the transformations in Smith reduction~\cite{KB}, split the cyclic factors by their primary orders, and use the transformations in both directions. For a quotient of generated solvable groups use the additional relations killing its kernel in the abelianization whenever the quotient is abelian. Preimages for a surjective additive map can be computed by integer linear equations with slack variables, as can generators of its kernel. Standard basis changes and congruence solutions are always made deterministic or fixed by a unique surviving transcript, and the slack variables are never counted.

For arbitrary $A\trianglelefteq B$ with $B$ generated solvable, one can use the cleared representatives of $xA$ for $x\in B$. Precompute the series for $B$ and the pivot rows of $A$ in its coordinates. Products and inverses use the original group followed by clearing. Identity is the representative of $A$. In a succession of sections keep the full preimages of subgroups in the original group, adjoining kernel generators and shortening by membership. Strict insertions double the order. Hence at every stage the lists and representatives have size bounded directly by the original input length. Operations on one section can request digits for the supplied fixed series by the unique normal word count. They require no recursion through the earlier sections.

\subsection{Permutation coordinates and the permutation selector}

We use the following elementary permutation procedures. On a generated permutation group, a point stabilizer table gives the order, membership, words as straight-line programs, and generators of successive point stabilizers. These are the standard polynomial permutation group operations used in Luks~\cite[Sections 2 and 6]{Luks}. For clarity, maintain a base of all points, and at each level one transporter per represented image of the next point under the previous stabilizer, with the identity for the base image. Sift by stripping representatives on the left. Sift input generators and close each level under its representatives and those of deeper levels and their inverses. At each edge of an orbit add a missing endpoint transporter or sift the difference with the stored one at deeper levels. A failed sift adds one table entry. There are at most quadratically many insertions, and the stored words can share all earlier expressions. Once closed, the edge rewrites telescope on a word and give the entire next stabilizer, by induction down the table. They prove that the product of the orbit lengths is the order and give words for all members.

One obtains a polynomial-length presentation in the input generators as well. Impose equality of each generator to its table expression and impose all final edge rewrites, with transporters written as their construction words. At a given level every word in that level's and deeper representatives reduces, by following its successive edges, to one representative times a deeper word. The last level is trivial. Thus the presented order is at most the product of orbit lengths, attained by the group. For $H/K$ append relations killing generators of $K$ in these words. For $h,h^\prime\in H$ equality in the quotient is the test $(h^\prime)^{-1}h\in K$. Membership in a generated subgroup of the quotient means membership of the candidate lift in the subgroup generated by $K$ and the supplied lifts. A preferred representative of a coset $hK$ is obtained by successively minimizing its point images using the deeper stabilizers of $K$. These facts also allow one to evaluate known homomorphisms and to convert presentations to different generating lists by word substitution, imposing both changes of generators.

A subgroup of the symmetric group has a unique table if at each level one takes the lexicographically first transporter for each possible image of the next point. Indeed, given one transporter, minimize the successive images on the remaining points using the deeper stabilizers. At each step all remaining choices form a coset of the next stabilizer. Recompute the table from all the supplied entries to check the code. A coset $vS$ has a unique least representative by the same argument. The order is at most $n!$, so the chain selector of Lemma~\ref{chain} applies. One can also restrict a test to a generated ambient permutation group by rejecting outside it. This recovers the permutation version of the signed selection principle, closely related to~\cite{AK}. Background on the permutation algorithms is given in~\cite{Seress}.

\section{An intrinsic action for the radical quotient}\label{domain}

For $G$ finite write $\Rad(G)$ for its largest solvable normal subgroup. A radical-free group is one with $\Rad(G)=1$. The point set for such a group must survive a change of generators and a change of the action by which we were given the group. Our choice consists of subgroups of its simple socle components. We count each conjugate separately. The stabilizers of these individual points will make the action faithful.
\subsection{Rooted primitive actions}

\begin{fact}[intrinsic simple domain]\label{simple} Let $T$ be nonabelian finite simple, given by generating permutations, or by a section as above. Given a polynomially bounded integer $B$, the full list
\[
 \mathcal M_B(T)=\{A<T:A\text{ maximal},\ [T:A]\le B\}
\]
is available, with generators for each subgroup. Its size is at most $C B^2$ for an absolute constant $C$. One can test whether the least proper subgroup index $\mu(T)$ is at most $B$ and, when so, restrict the list to all subgroups of that index. Given an isomorphism by generator images, the induced bijections on these lists are available. The same proof works with any presentation by polynomial-length straight-line relators known to present $T$ exactly, for output of subgroup generators as words.

\end{fact}
\textbf{Proof.} The crucial bound concerns actual maximal subgroups, including all conjugates. By Liebeck, Martin and Shalev, Theorem 1.1~\cite{LMS}, for finite simple $T$ the quantity
\[
 \sum_{A\text{ maximal in }T}[T:A]^{-2}
\]
tends to zero as $|T|$ tends to infinity. It is bounded by an absolute constant over all these groups, which proves the stated list bound. Only existence of a fixed polynomial bound is needed for the complexity inclusion.

For $2\le m\le B$ guess the images of the ordered generators of $T$ in $\operatorname{Sym}(m)$. Check the relators, transitivity and primitivity. To check primitivity, for each point other than the root start by identifying it with the root. Close the equivalence relation under generator images and inverses. A proper nontrivial result for any point witnesses imprimitivity, and a nontrivial block system would be detected in this way. In a transitive action the blocks containing the root correspond to intermediate subgroups over its stabilizer, by identifying the action with left cosets. Thus primitivity means that the stabilizer is maximal.

Label the root $1$. Require the given numbering to equal the discovery order of a breadth-first traversal from $1$ with the generators and inverses in a fixed order. For a fixed subgroup $A$ the rooted transitive action with stabilizer $A$ is unique up to a unique rooted equivariant bijection, since the coset $gA$ must map to the image of the root under $g$. The traversal removes all labelling choices. This gives one code per actual subgroup, not just per conjugacy class. Orbit paths give words $u_j$ taking the root to each $j$ with $u_1=1$. The words $u_{xj}^{-1}x u_j$ for generator letters $x$ generate the stabilizer by telescoping.

To obtain the full list guess a strictly sorted list $I$ of valid codes. Multiply by the signed sum over all strictly sorted lists $J$ of further valid codes disjoint from $I$ with sign $(-1)^{|J|}$. Include the empty list. Both lengths have the fixed bound above. The inner sum is $(1-1)^{|\mathcal M_B(T)|-|I|}$. Only the complete list survives, with weight one. Filtering on any of its bits gives the assertion. All group relators and traversal checks are performed on one polynomial-size list per branch. The minimum-index variant follows since a proper subgroup of least index is maximal.

For known isomorphisms, map each list of subgroup generators and find the corresponding target subgroup by containment at equal index. Membership in a listed subgroup is the root-fixing test in its stored action. With permutation or section inputs, words in the original letters are available by the table procedure. For abstract presentations this last evaluation requires the isomorphism on generators as target words. $\square$

\begin{fact}[faithfulness and uniqueness]\label{faith} Let $J$ have trivial solvable radical and write $S=\operatorname{Soc}(J)=\prod_i T_i$ as a product of nonabelian simple groups. Suppose $\mu(T_i)\le B$ for every factor. Form
\[
 \Omega_B(J)=\coprod_i\mathcal M_B(T_i).
\]
One may instead use all the minimum-index subgroups in each component. With the same convention and bound on both sides, conjugation gives a faithful permutation representation $\theta_J$ of $J$ on this set, functorial for all abstract isomorphisms. Its centralizer in the full symmetric group is trivial. Consequently permutation transporters between the resulting groups correspond bijectively to abstract isomorphisms of the groups $J$.

\end{fact}
\textbf{Proof.} The socle is the product of the minimal normal subgroups. Each such subgroup is characteristically simple, hence a direct product of isomorphic simple groups. Indeed the distinct automorphic images of a minimal normal subgroup of a characteristically simple group commute and generate the group, and in the nonabelian case their centers are trivial, giving a direct product and simplicity of each factor. The abelian case is excluded by the radical assumption. The simple direct factors of $S$ are precisely its minimal normal subgroups. To see this, a normal subgroup projecting nontrivially to a simple factor contains that factor by commutation with it. All isomorphisms therefore permute the factors and act on the indicated subgroups. The centralizer $C_J(S)$ is trivial, since otherwise it contains a minimal normal subgroup of $J$ lying in $Z(S)=1$.

Every $A\in\mathcal M_B(T_i)$ is self-normalizing, by maximality and simplicity. Conjugation by $T_i$ on its list is nontrivial, hence faithful. Thus $\theta_J$ is faithful on $S$, and its kernel centralizes $S$ since that kernel is normal and meets $S$ trivially. For a point $A$ the stabilizer in $S$ is
\[
 A\times\prod_{j\ne i}T_j .
\]
Distinct points have distinct stabilizers. Any permutation centralizing $\theta_J(S)$ must preserve each stabilizer and hence fixes every point. An abstract isomorphism induces a transporter by functoriality. Conversely a transporter induces an isomorphism by faithfulness. It agrees with the transporter obtained from this isomorphism since their ratio centralizes the source action. For $J=1$ use the empty set. $\square$

This treats all permutations of isomorphic simple factors and all outer automorphisms. No lists of outer representatives or preferred simple-group names are required.

\subsection{Finding the domain for an arbitrary permutation section}

\begin{fact}\label{domainlemma} Let $X=H/K$ as above. Generators for the full preimage $A$ of its solvable radical are available. So are the components and the action of $J=H/A$ in Lemma~\ref{faith}, with any common $B\ge n$. These assertions do not require an input representation of $H/K$ as permutations of polynomial degree.

\end{fact}
\textbf{Proof.} The product of two normal solvable subgroups is solvable by the extension property, so the largest such subgroup exists and is characteristic. For $h\in H$, membership in $A$ is equivalent to solvability modulo $K$ of the subgroup generated by $K$ and the normal closure of $h$ in $H$. Compute that subgroup by adjoining conjugates under the generators and their inverses, retaining entries only on strict growth. To test solvability, replace the current group $Y$ by $[Y,Y]K$ until reaching $K$ or stabilizing above it. Obtain $[Y,Y]$ by closing generator commutators under conjugation in $Y$. All ascents and descents have length at most $\log_2(n!)$. Generation, membership and equality use the permutation table. This is therefore a polynomial-time element test for a subgroup of $H$. The signed permutation selector gives generators for $A$. The quotient $J$ has trivial solvable radical since the inverse image of a solvable normal subgroup modulo a solvable radical would be solvable.

We describe a procedure to obtain all the simple components of $\operatorname{Soc}(J)$. We use Luks's composition-series algorithm, Section 6~\cite{Luks} only on actual subgroups of $\operatorname{Sym}(n)$. See also Kantor and Luks, P10 and P15~\cite{KL} for related computations in quotients.

First recall a structural fact. A nonabelian simple subnormal subgroup $T$ of a finite group $Y$ has normal closure a direct product of its distinct conjugates and this is a minimal normal subgroup of $Y$. Induct on $|Y|$, the case $T=Y$ being immediate. Otherwise take a proper normal subgroup $Z$ in which $T$ is subnormal. The closure in $Z$ is minimal normal in $Z$ by induction. All its $Y$-conjugates are minimal normal in $Z$. Distinct ones commute and their centers are trivial, so their product is direct. Inside each, the conjugates of $T$ are exactly its simple direct factors by induction. These factors form a single $Y$-orbit. A subgroup normal in $Y$ inside the product is a product of factors by the commutator argument of Lemma~\ref{faith}, hence is either trivial or the full product. Also an abelian simple subnormal subgroup lies in the solvable radical. Indeed its normal closure in the preceding proper normal group is solvable by induction, and the product of the conjugates of that closure is solvable since they are normal in that preceding group.

Starting with the trivial product $S_0$, suppose we have a product $S_0$ of distinct minimal normal subgroups in $J$. Find the preimage $Y$ in $H$ of $C_J(S_0)$ by a signed subgroup selection. Test the commutators of a candidate with the known component generators for membership in $A$. If $Y=A$ stop. Otherwise take an ascending composition series of $Y$ in its original permutation representation and project to $Y/A$. The first nonidentity image is a simple subnormal subgroup of $J$, since the preceding image is trivial and $Y/A$ is normal in $J$. It must be nonabelian by the preceding fact. Generate its distinct conjugates under the generators of $H$ by orbit traversal, keeping subgroups of $J$ by their full preimages in $H$. Compare by ordinary subgroup equality. There are at most $\log_2 |J|$ distinct conjugates by the direct product property. Their product is a new minimal normal subgroup inside the centralizer of $S_0$ and meets $S_0$ trivially. Adjoin it and repeat. At termination any missing minimal normal subgroup would centralize all recorded ones, which is impossible. Every list can be shortened on insertion by membership. Each centralizer call has only the current explicit lists as input.

Every resulting component $T$ is a section $Y_0/A$ of permutation degree $n$ in the sense of its presentation. In fact $\mu(T)\le n$. To see this more generally for a nontrivial quotient $Y_0/A$, choose a nontrivial orbit of $Y_0$. If $A$ has more than one orbit there, the action on its orbits is transitive of degree between two and $n$ and factors through the quotient. Otherwise $Y_0=A(Y_0)_x$ for any point $x$ of that orbit. The same quotient is then a quotient of the point stabilizer on $n-1$ letters. Descend until the first case occurs.

Apply Lemma~\ref{simple} to each component using its presentation by generators of the preimage and relations killing $A$. Conjugation by each generator of $H$ sends each component subgroup in the list to a subgroup in the matched component. This is testable by comparing their full preimages, generated by $A$ and the lifted words. Hence we obtain the required permutation action on $\Omega_B(J)$, given by images of the original generators. The only kernel in $H$ is $A$ by Lemma~\ref{faith}. $\square$

\subsection{The size of the domain}
For the two inputs the bound $B$ can be the larger of the permutation degrees and two. In one section there are at most $\log_2(n!)$ components, each contributing at most $CB^2$ points. An absolute constant suffices here because the assertion is existence of a polynomially bounded verifier. Fix any integer exceeding the uniform bound in the proof of Lemma~\ref{simple} as a constant of the verifier. This requires no input-dependent advice. No recognition by Lie type enters the procedure. We use the classification-dependent estimates in~\cite{LMS} through their numerical consequence. If the groups have trivial socle after passage to the radical quotient, that quotient is trivial, and the action on the empty set represents it.

For an illustration consider $J=A_5^u$ and take $B=5$. Its groups of proper index at most five in each component are the five point stabilizers. Indeed simplicity excludes smaller degrees by order. A subgroup of index five has order twelve. On the natural five letters it is intransitive. Without a fixed point it would have orbits of sizes two and three, placing it in $(S_2\times S_3)\cap A_5$ of order six, impossible. Thus the domain has $5u$ points. The construction keeps all the points in all the blocks, so permutations of the simple factors are visible. In general no choice of a single conjugacy class of subgroups is required to be invariant under the outer automorphisms.

\section{All radical layers in one projection}\label{layers}

\subsection{A solvable radical beneath an arbitrary top comparison}

We give an interface that explains what information is needed in addition to the abelian derived layers. Let $R$ be the solvable radical of $G$, with generators available, and let $J=G/R$. Suppose a faithful permutation realization of $J$ on a polynomial-size domain is available on the images of the generators of $G$. Assume every abstract comparison of the two radical quotients is induced between their domains by a bijection. Use the corresponding data on the target. Assume all prime divisors of the \textbf{radicals} are polynomially bounded in the original input length. The radicals may have unbounded derived length.

\begin{fact}\label{lifts} Under these hypotheses, nonemptiness for an arbitrary comparison coset in $\operatorname{Iso}(G,G')$ has a signed decision bit. A quotient transporter need not have a unique permutation representative.

\end{fact}
\textbf{Proof.} A permutation of the domain gives a proposed comparison of $J,J'$ by conjugation. Check transporter membership on generators and by order. A fixed ordering identifies two domains of equal size with the same set. If their sizes differ no quotient comparison exists by hypothesis. The transporter, when nonempty, is a translate of the permutation normalizer and maps onto all quotient comparisons. The ratio of two transporters induces the ratio of their comparisons. This suffices even if the centralizer is nontrivial.

Here are explicit coordinates for the lift. For the generated permutation image $J$, record a table using the projected original generators. A table word for $y\in J$ gives a fixed lift $s(y)$ by evaluation upstairs. Any element supplied by an original word has a quotient image by applying the same word to the projected generators. For elements given only by valid group encodings, the image is also obtainable without a supplied evaluation algorithm. There is exactly one $y\in J$ with $s(y)^{-1}g\in R$. Guess its permutation and verify membership in the generated solvable subgroup $R$ with the signed coordinate procedure. The selected bits of $y$ are available. Thus use $s(y)r$ with $r$ in the preferred coordinates of $R$. Keep a record of each original generator in these coordinates.

Let $R_i=R^{(i)}$, $Q_i=G/R_i$ and $A_i=R_i/R_{i+1}$. Then $Q_0=J$. The words of $R$ use a prime subnormal series refining the derived series. In $Q_i$ retain only the digits before $R_i$. In particular multiplication in every $Q_i$ may use multiplication in the original group followed by fixed coordinate extraction and truncation. For a presentation take the letters of the surviving radical series together with lifts of the top permutation generators. Include the radical presentation, conjugation of radical generators by each lifted generator, and every top relator with its actual radical value expressed as a word in the surviving radical letters. This presents $Q_i$. Indeed the subgroup on the radical letters is finite of order at most $|R/R_i|$ and normalized by the other letters, since conjugation maps it into itself. The quotient is a quotient of the presented top group. The bound $|J||R/R_i|$ is attained by $Q_i$. All relators use polynomial-size straight-line words. Each $R_i$ is characteristic in $G$, and the radical of $Q_i$ is $R/R_i$ by the extension property. All stated layers are intrinsic.

Fix one transporter of $J$ and one additive comparison $\beta_i$ for every $A_i$, after rejecting different radical lengths or types. For these prescribed maps we show that the fibre of group comparisons can be tested with bounded signed depth. At $Q_0$ there is exactly the given comparison, with trivial ambiguity subgroup. At $Q_i$ retain either failure or the complete fibre $f_iD_i$ of comparisons inducing the fixed top and earlier layer maps, by the actual map $f_i$ and generators of $D_i$. The group $D_i$ consists of automorphisms of $Q_i$ trivial on that top and those layers.

For $e\in D_i$ test whether $(f_ie,\beta_i)$ lifts to $Q_{i+1}$. Fix arbitrary lifts of the quotient generator images, allow shifts on their left by the abelian kernel $A'_i$ and send the additional kernel generators to their prescribed images. In a word the left shifts obey
\[
 (u g)(v h)=(u+g\cdot v)(gh),\qquad
 (u g)^{-1}=(-g^{-1}\cdot u)g^{-1}.
\]
The action on $A'_i$ is defined by conjugation since the kernel is abelian. Thus each relator gives an affine additive equation in the shifts, including those relators expressing the action on the kernel. The constant lies in $A'_i$ since the quotient comparison is valid. Evaluate at zero and the cyclic generators to obtain the system. Solve the integer congruences with slack variables by Smith reduction~\cite{KB} in cyclic coordinates. A solution gives a homomorphism by the checked presentation and an isomorphism by the endpoint maps. Conversely every lift occurs. The quotient $Q_i$ need not be solvable.

The passing $e$ form an empty set or a coset of
\[
 C_i=\{e\in D_i:(e,1_{A_i})\text{ lifts on the source}\}
\]
by taking ratios and composing with source lifts. On success the solvable coset selector yields one such $e$ and generators of $C_i$. Lift $f_ie$ to obtain $f_{i+1}$. Lift the generators of $C_i$ with identity on $A_i$ and adjoin the homogeneous kernel from the source equations with both endpoints fixed to identity. These generate $D_{i+1}$ because its image is exactly $C_i$.

The homogeneous kernel is abelian. An automorphism in it has the form $g\mapsto\delta(gA_i)g$ with $\delta$ a crossed homomorphism from $Q_i$ into $A_i$. This follows by taking the left displacement, which is independent of the representative since the automorphism fixes the kernel pointwise. Composition adds the displacements. In particular $D_{i+1}$ is solvable by induction. The nonabelian inner automorphisms of the top group do not belong to the ambiguity group merely by virtue of being inner. The top map was fixed as an actual comparison, including its action on the socle. At the last fibre apply the solvable selector to the external test on $f_iD_i$. Its positive set is empty or a coset by intersection.

Finally project the original comparison coset to the top isomorphism and the tuple of all layer maps. This is empty or a comparison coset by functoriality. Pull the top coordinate back along the permutation transporter. In the nonempty case, taking ratios with one accepted pair identifies the pullback with a subgroup of the product of the top permutation normalizer and all the layer automorphism groups. The preceding fibre test is its translated membership test. For a fixed permutation, test the layer tuple jointly in $\prod_i\operatorname{Aut}(A_i)$ by Theorem~\ref{additive}(1). This leaves an empty or coset predicate on permutations, decided by the permutation selector. Neither a reference comparison nor a splitting of projected subgroups as products is used.

The size control here matters. All quotients use the same top table and original radical coordinates. A map and its inverse are stored as actual values on the fixed letters. Check the presentations and both composites to verify an inverse, which is unique. Evaluation uses fixed words in these letters. Each shift system is built afresh in the original coordinates, and its solution is reduced to group elements. Each list for $D_i$ may be shortened by generated-subgroup membership to at most the bit length of one automorphism encoding. Each lift step therefore invokes a fixed solvable selector on explicit data. Its operations and affine test never invoke a selector from an earlier lift step. The polynomially many adaptive answers use one transcript of independent factors. The external test, joint layer decision and permutation decision add only a fixed number of signed substitutions. $\square$

\subsection{Verification of the lifting algorithm}
Three implementation details of Lemma~\ref{lifts} have a bearing on the complexity bound.

\paragraph{Affine tests in full coordinates.}
For each $Q_{i+1}$, the kernel letters are exactly the part of the chosen radical letter list that disappears in $Q_i$. The image of each such letter is fixed by $\beta_i$. There is one independent left displacement from $A'_i$ for each other letter. For a relator $w$ denote its value as a function of these displacements by $F_w$. In the presentation of $Q_{i+1}$ the equation $w=1$ can be evaluated after each multiplication by keeping only a group constant and an additive displacement. Thus $F_w-F_w(0)$ is a homomorphism to $A'_i$. Collect the equations into $Lz=-F(0)$. If the input and output moduli form diagonal matrices $D_1,D_2$, then $LD_1$ has all its columns in the lattice $D_2\mathbb Z^s$. An integral preimage of $-F(0)$ under $[L\ \ D_2]$ gives a particular solution. Project the lattice kernel of this matrix to the first coordinates and reduce modulo $D_1$ for the homogeneous solutions. At identity endpoints the correspondence with crossed homomorphisms is additive, so the resulting homogeneous solutions generate the required automorphism kernel. This uses only polynomial-bit integer matrices even when relators describe very long words. Evaluation on each cyclic basis element can use the straight-line circuit directly.

\paragraph{Storing maps.}
We can verify an inverse from the same presentations and two identity composites. The quotient letters on each side have fixed lifts to their own original input groups. In a map composition one substitutes words for the images and evaluates, storing the result in the same fixed coordinates. There is no accumulation of word lengths. Shortening a generator list of the ambiguity group uses only the subgroup algorithm of Proposition~\ref{coordinates} on explicitly encoded automorphisms. Even if some images have been computed by signed tests, their concrete encodings suffice in the next test.

\paragraph{Permission to test a comparison.}
It is sufficient that an external test work on genuine isomorphisms only. When a quotient transporter or a field comparison fails a preliminary validity test, give the corresponding branch weight zero. For correct data a lift to the full group is a genuine comparison by the presentation and the two endpoint isomorphisms at each step. The final ambiguity group is supplied by generators of actual automorphisms, so testing $f_ie$ there does not require testing validity of an arbitrary table of images.

\subsection{Proofs of Theorems \ref{mainperm} and \ref{mainlift}}

For $X=H/K$, use Lemma~\ref{domainlemma} and the same $B$ on the two sides, for example the larger permutation degree with minimum two. The generators of $A$ project to generators of the solvable radical $R=A/K$. Elements of $X$ have unique coset encodings by the permutation table. The top action on $J=H/A$ is computed on the input generators by Lemma~\ref{domainlemma}. Lemma~\ref{faith} handles every isomorphism of the top groups. Every prime dividing $|X|$ is at most $n$ since $|X|$ divides $n!$. Lemma~\ref{lifts} applies. All the input group and normality checks for section presentations are ordinary permutation operations. For plain abstract isomorphism take the test accepting every genuine comparison and reject invalid section presentations. This proves the first assertion of the theorem.

For the supplementary-input version let $g_1,\ldots,g_t$ be the generators and let $h_iK$ be their images. Replace $H$ by $\langle K,h_1,\ldots,h_t\rangle$. Obtain a presentation of the image $H/K$ on these exact letters by using generators of $K$ as extra permutation letters and then replacing them by the identity in the quotient presentation. Let $F$ be the kernel of the promised map. The relators evaluated on the $g_i$ normally generate $F$. Indeed they lie in $F$, and imposing them on $G$ gives a quotient which is itself a quotient of the presented image and still maps onto that image. The orders force equality.

Compute the normal closure by retaining generator enlargements and adjoining conjugates under the $g_i$ and their inverses. All intermediate lists generate subgroups of the solvable $F$, so generated-subgroup membership with straight-line provenance applies even inside the nonsolvable ambient $G$. Each insertion at least doubles the order. This gives a generating list of $F$ without testing the original map outside its supplied generator values.

Again apply Lemma~\ref{domainlemma} to $H/K$. Lift the generators of $A/K$ using their table words on the $h_i$ and kernel letters, replacing the latter by the identity. Together with $F$ these lifts generate the full preimage $R$ of $A/K$. It is solvable and normal, and the quotient has trivial radical. Hence it is exactly the solvable radical of $G$. Its primes divide $|F|$ or $n!$ and meet the required bound. Compose the top permutation action with the given generator images to obtain the input to Lemma~\ref{lifts}. No isomorphism is required to respect any extra choice of map to $H/K$. This proves the theorem. $\square$

\subsection{Consequences and limits}

The theorem covers arbitrary direct powers and mixtures of nonabelian simple permutation groups, even as the factors and their multiplicities vary. A product of explicit simple multiplication tables is covered by the disjoint union of their regular actions, whose degree is the sum of their orders. The radical-free case admits more than a decision bit. Its permutation transporters are in bijection with the abstract comparisons, so the permutation coset selector recovers a comparison and generators of the tested subgroup when the set is nonempty. To use an external test, decode the image of each source generator by conjugating its domain permutation and expressing the result in the target generators. The selected generators of the permutation stabilizer decode on the source by the same rule.

The general assertion is a signed decision theorem. A black-box presentation alone need not provide a polynomial-degree quotient representation with solvable kernel. The part of the proof that uses polynomially bounded radical primes is the joint comparison test on the additive layers. Neither this hypothesis nor the availability of the top action is inferred here for arbitrary black-box inputs.

\section{Separating the primes in solvable groups}\label{hall}

For the remainder of the group argument suppose the two generated groups are solvable. Multiply the independent solvability tests of Proposition~\ref{coordinates} into the final answer. The unbounded primes in a solvable black box can be exponentially large as integers. An algorithm requiring a list of length polynomial in their values would be inadequate. The following decomposition isolates the large-prime comparisons in a class where structured additive data suffice.

\subsection{The cutoff}

\textbf{Prime separation lemma.} For a finite solvable group $G$ set
\[
 m=\max\bigl(\{1\}\cup\{\nu_r(|G|):r\text{ prime}\}\bigr).
\]
Take $s=m+1$. If $m\ge2$ and $m+1$ is not a Fermat prime, one may instead take $s=m$. Call primes at most $s$ small. Put $N=O_{\rm small}(G)$ and let $L$ be a large Hall subgroup. Then

\begin{enumerate}
\item $NL$ is normal in $G$.
\item The image of $L$ in $\operatorname{Aut}(N)$ is abelian.
\item $[L,L]$ is nilpotent and every Sylow $p$-subgroup of $L$ has class strictly less than $p$.

\end{enumerate}
Any larger cutoff also works. The choice $s=m$ fails in general, already at $m=16$. No hypothesis on derived length is used.

Compare orders first in the isomorphism problem. The prime series supplies the common factored order, so the same cutoff is available on both sides. For padded encoding length $b\ge2$ the simpler threshold $s=b$ also works. Indeed $m\le b$, and $m=b$ forces order $2^b$.

Here $\nu_r$ denotes the exponent of $r$ in a positive integer, $O_{\rm small}$ is the largest normal subgroup supported on the small primes, and a large Hall subgroup has order the entire large part of the group order. We use Hall's theorem for solvable groups~\cite{Hall}. We give the construction with explicit generators below.

\subsection{Chief factors and the prime threshold}

Every elementary abelian section of any subgroup of $G$ has dimension at most $m$ over its prime field. We use Dixon, \emph{Normal p-subgroups of solvable linear groups}, main theorem, p. 545~\cite{Dixon}. For a finite solvable completely reducible linear group of degree $d$ over a perfect field and an odd prime $\ell$, its Sylow $\ell$-subgroup is normal if $\ell>d+1$, or if $\ell>d$ and $\ell$ is not a Fermat prime. This follows by setting the bound on the logarithm of the index of the $\ell$-core equal to zero. The characteristic may itself be $\ell$.

Apply this result to every conjugation image of $J=G/N$ on a chief factor of $J$. The factors are irreducible over finite prime fields. Each image has a normal large Hall subgroup, the product of its normal large Sylow subgroups. The common kernel $C$ on the factors is nilpotent. Indeed for a chief series $J_i$ the commutators $[C,C\cap J_i]$ lie in $C\cap J_{i+1}$. Since $C$ is normal, its small Hall subgroup is characteristic in $C$ and normal in $J$. It is trivial by the definition of $N$. Thus $C$ is large. The intersection in $J$ of the inverse images of the normal large Hall subgroups is large modulo $C$ and has small index, by the two product embeddings. It is the unique large Hall subgroup of $J$. Its inverse image is $NL$.

Here is the elementary small-dimension observation used twice below. A solvable irreducible linear group over an algebraically closed field whose prime divisors all exceed its degree acts on a one-dimensional space. Indeed a normal subgroup of order a power of the characteristic has a nonzero fixed space and so acts trivially. For a normal $r$-subgroup in other characteristic, every irreducible constituent of the restriction is linear. Otherwise its faithful $r$-group image has a noncentral element central modulo its center. Together with the center this generates an abelian normal subgroup, and fewer than $r$ distinct weight spaces cannot be permuted nontrivially by an $r$-group. Irreducibility would force the noncentral element to act as a scalar. Now the full linear group also fixes each weight space of the normal $r$-subgroup, for the same degree reason. Thus all normal primary subgroups act by scalars. If the group modulo its center were nontrivial, a minimal normal subgroup of this solvable quotient would lift to a noncentral nilpotent normal subgroup, contradicting the conclusion for its characteristic Sylow subgroups.

Apply the observation to the action of $L$ on each primary component modulo its prime of each derived factor of $N$. These actions are completely reducible by coprimality, so their images are abelian. The kernel in $\operatorname{Aut}(N)$ is small. On an abelian $r$-group, automorphisms acting trivially modulo $r$ form an $r$-group by the filtration by powers of $r$. For a normal abelian layer $A$ the kernel of simultaneous action on $A$ and the quotient embeds in the additive group of functions from the quotient to $A$ by $g\mapsto f(g)g^{-1}$. Iteration gives the assertion. Consequently the image of $L$ on $N$ is abelian as well.

For the chief factors of $L$ apply the observation after extension of scalars and passage to irreducible composition factors. The commutator subgroup acts trivially on every such constituent. Its image on the original chief factor of characteristic $p$ is therefore a normal $p$-group, since the action after extension is unitriangular. The nonzero fixed space over the original field is invariant, so this image is trivial. Intersecting a chief series with $[L,L]$ proves nilpotence. Finally the class of any Sylow $p$-subgroup is at most $\nu_p(|G|)\le m<p$.

\subsection{A sharpness example}

Let $m=2^k\ge16$ with $\ell=m+1$ prime. The case $k=4$ suffices. Put $E=\mathbb F_{m^2}$, write $\bar x=x^m$, and choose $c$ with $c+\bar c=1$ by surjectivity of relative trace. On $R=E\times\mathbb F_2$ use the product
\[
 (x,a)(y,b)=(x+y,a+b+\operatorname{Tr}_{E/\mathbb F_2}(cx\bar y)).
\]
Bilinearity gives associativity. The commutator pairing is $\operatorname{Tr}_{E/\mathbb F_2}(x\bar y)$, nondegenerate by trace duality. Thus $Z(R)=R'=\{0\}\times\mathbb F_2$. Multiplication on $E$ by a generator of the norm-one group preserves this product and gives an automorphism of order $\ell$. Write $H=R\rtimes C_\ell$. Its displayed Sylow $\ell$-subgroup is not normal, since two normal subgroups of coprime order would commute.

Choose a prime $q>\ell$ with $\ell\nmid q-1$. Such primes are unbounded since for any finite list one can take a prime divisor not congruent to one modulo $\ell$ of $\ell$ times the product of the listed primes minus one. Include every prime at most $\ell$ in that list.

Let $z$ be the nonidentity central element of $R$ and set $e=(1-z)/2$ in $\mathbb F_q[R]$. The algebra $e\mathbb F_q[R]$ has dimension $m^2$, with basis $eg$ for representatives of $R/Z(R)$. Every basis element other than $e$ is negated by conjugation by some element of $R$, so the center is exactly $\mathbb F_q e$. Semisimplicity and the finite division ring theorem give the full matrix algebra $M_m(\mathbb F_q)$. The induced representation of $R$ is faithful by the basis description. The automorphism of order $\ell$ fixes $e$, so on the unique simple module it is implemented by an invertible matrix whose $\ell$-th power is scalar. Since powering by $\ell$ is bijective on $\mathbb F_q^\times$, rescale to make that power one. The representation extends faithfully to $H$, since no nonidentity element of the complement acts by an inner automorphism of $R$.

Take $G=\mathbb F_q^m\rtimes H$. The largest prime exponent in its order is $m$, since $2k+1\le m$. Every normal subgroup supported on primes at most $m$ centralizes the normal translation group by coprimality. Faithfulness makes its centralizer just the translation group, so the small radical at this cutoff is trivial. A normal Hall subgroup supported on primes greater than $m$ would project to a normal Sylow $\ell$-subgroup of $H$, impossible. This verifies the claimed obstruction within solvable groups themselves.

\subsection{Constructing Hall subgroups, cores and conjugators}
Fix a set of prime divisors $\pi$ of a solvable group. The goal is a Hall $\pi$-subgroup, with no search through its possible conjugates. The computational versions of the complement and conjugacy arguments below will also be needed after a change of the ambient group.

At each step of the Hall construction the current subgroup in a section $B/A$ can be stored by a list in the original ambient group generating its preimage. Adjoin generators of $A$ to lifts and shorten by generated-subgroup membership. A strict insertion at least doubles the order. Hence at most $b$ retained ambient generators suffice. Quotient elements are representatives cleared modulo $A$, and all operations use multiplication in the original group followed by clearing. Even if $B$ itself varies, its current list is an ordinary input to Proposition~\ref{coordinates}. This prevents the representation of a quotient operation by a growing chain of earlier quotient operations.

Refine each characteristic derived factor by the primary parts belonging to $\pi$ and $\pi'$. For the lift of a Hall $\pi$-subgroup $J$ through an abelian kernel $A$, its full inverse image is appropriate if $A$ is a $\pi$-group. Otherwise the orders of $A,J$ are coprime. Averaging a factor set over $J$ proves existence of a complement and averaging a crossed homomorphism gives conjugacy by $A$. Indeed for a factor set $f$ the cocycle identity averaged in its last variable yields
\[
 f(g,h)=z(g)+g z(h)-z(gh),\qquad z(g)=|J|^{-1}\sum_t f(g,t).
\]
These averages prove existence without entering the computation. Take the prime-series presentation of $J$ and lifts of its letters. Correct the lifts on the left by elements of $A$. The relators become affine maps into $A$, using the product and inverse rules of Section~\ref{layers}. A particular solution of the congruences gives a section. Its generating list is immediately re-encoded in the original coordinates. No consistent family of arbitrary trial lifts is assumed.

Given a Hall subgroup $P$, iterate $P\mapsto P\cap\bigcap_{s\in S}sPs^{-1}$ for the supplied generators $S$. A fixed point is normal by equality of orders. It contains the largest normal $\pi$-subgroup because that subgroup lies in every Hall $\pi$-subgroup. Each strict step halves the order at least. Intersection uses the stored subgroup generators and Corollary~\ref{ambient}. It never invokes the previous intersection test as a membership predicate. The same reasoning handles normalizers and simultaneous conjugators using that all successful conjugators through one solution are a translate of the common stabilizer.

In more detail, for a fixed simultaneous conjugation problem with constraints $x b_i x^{-1}=c_i$ in the common ambient group and $x$ in a specified solvable subgroup $R$, a solution set through $x_0$ is $x_0C_R(\{b_i\})$. We apply Lemma~\ref{chain} and immediately evaluate a selected solution in the original group. A normalizer of a generated solvable subgroup is tested by containment on the conjugated generators, since the orders agree. In all these calculations a section of a homomorphism onto a generated solvable group can be evaluated by its preferred words and lifts of the generators. Relations for an abelian kernel are checked as in Section~\ref{layers}. Applying this to one abelian factor at a time constructs a Hall subgroup even when a prime has very large value.

\subsection{Two mutually compatible actions}

Use $T$ for a small Hall subgroup of $E=N_G(L)$ and $U=NT$. By conjugacy of large Hall subgroups in $NL$, one has $G=NE$, and $E=L\rtimes T$. Also $N\cap E=C_N(L)\le T$. Thus $G=UL$ with unique factorization and $U\cap E=T$. One must allow $T\cap N\ne1$. A comparison can be adjusted first by conjugation in the target radical to align $L$, then in the target large Hall subgroup to align $T$. These conjugations preserve the induced comparison modulo $NL$.

For a comparison $f:U\to U'$ taking $N,T$ to their partners the exact remaining test is the existence of $h:L\to L'$ with
\[
 f({}^ln)={}^{h(l)}f(n),\qquad h({}^tl)={}^{f(t)}h(l).
\]
Indeed for $u=nt$ use $lu=({}^ln)t({}^{t^{-1}}l)$. This verifies the product law for $ul\mapsto f(u)h(l)$ for any choice of $n,t$. Uniqueness of the $UL$ factorization is sufficient.

Transport the first action by $f$ and compare its image with the target image by mutual generator membership. These are separately abelian groups by the prime separation lemma. No solvability promise about a group generated jointly by two different automorphism images is needed. On equality the common image $W$ defines prescribed arrows $j:B\to W$, $j':B'\to W$, where $B=L/[L,L]$. The first equation says exactly $j'\bar h=j$. Identify the two external groups $T,T'$ by $f$ for the second equation.

The notation $\,{}^g x$ denotes $gxg^{-1}$. The map $f$ in this step is a full isomorphism of the small Hall groups, and $h$ is required to be an isomorphism of the large Hall groups. The action on $N$ is an action by actual automorphisms, and its image comparison can be tested using preferred words in $N$ and $N'$. Comparing two generated abelian images by mutual membership avoids treating their join as solvable. Check orders of all the marked subgroups first. No computation of $\Aut(N)$ is used.

\section{A comparison over the common abelian quotient}\label{lie}
\subsection{Local groups and invariant complements}

For each $p\mid |L|$ set $M=[L,L]$, $R=M_p$, $E_p=L/M_{p'}$, $P=B_p$, $D=B_{p'}$, and $K=\pi^{-1}(P)$ in $E_p$ for the projection $\pi:E_p\to B$. The group $K$ is a normal Sylow $p$-subgroup. Use every prime, even when $R=1$ or $P=1$. The natural comparison with the fibre product $\prod_B E_p$ is injective and the order of the latter is $|B|\prod_p |M_p|=|L|$. Treat $L=1$ separately.

\textbf{Complement alignment.} In $\pi^{-1}(D)\rtimes T$ the subgroup $R$ is normal Sylow, since $T$ is small. Take a complement to $R$. Its subgroup above $T$ in $D\rtimes T$ is conjugate to the specified $T$ by an element of $R$ inside $R\rtimes T$. Conjugate the complement accordingly. Its intersection with $\pi^{-1}(D)$ gives a $T$-invariant subgroup mapping isomorphically to $D$. Any two complements containing $T$ are conjugate by $R$, and that conjugator centralizes $T$ since in each complement the lift of every element of the specified $T$ is the same. Thus an equivariant comparison may be adjusted by $C_{R'}(T')$ to preserve the chosen complements. The correction acts trivially on $B'$ and preserves the external equivariance. Complement conjugacy without this last centralizer check would be insufficient.

For implementation let $M_{p'}$ denote the product of all Sylow subgroups of $M$ except its $p$-part. These subgroups are available by Hall selection. The preimage $\pi^{-1}(D)$ is obtained from lifts of a generating list of $D$ and the generators of $R$. Likewise the same construction gives $K$ from $P$. Apply Hall selection to $\pi^{-1}(D)\rtimes T$ at the primes other than $p$. The ambient groups here are solvable, represented by pairs in the specified section and in $T$, with operations evaluated by the supplied conjugation action. Compute the lifts of the specified generators of $T$ inside this complement by evaluating preimage words under its bijection onto $D\rtimes T$. Apply the simultaneous conjugation test in $R$ to align them. Now $E_p=K\rtimes D$ in the chosen coordinates, with compatible $T$-action.

\subsection{Field labels and their multiplicities}

\textbf{Separating the primary comparisons.} On $R/\Phi(R)$ record the distinct geometric characters of $D$, inflated to $B$ by triviality on $P$. The representation is semisimple, and changing the section has no effect on this quotient. Include the prime and the degree of the field of values as tags. Use all embeddings in the common field models. A genuine comparison induces a permutation comparison by inverse pullback, with no choice among equal characters because each distinct character is used just once per prime. Dimensions bound the total number of labels. Multiplicities lost here are checked by the actual local comparisons below.

Here $\Phi(R)=R^p[R,R]$ by the Burnside basis theorem~\cite{Isaacs}. Compute the elementary abelian quotient in the abelianized presentation using Smith reduction and reduction modulo $p$. Conjugation by the chosen lifts of generators of $D$ supplies the matrices on this quotient. The commuting matrices generate a commutative reduced algebra since each has order prime to $p$ and the matrices are simultaneously diagonalizable over the algebraic closure. Form the algebra by closing the span of the identity under multiplication by the generators. Split it into fields by the operations of Section~\ref{field}. Each projection of $D$ to one of these fields, followed by each Frobenius embedding, gives one geometric character. They are distinct since the matrices generate the algebra. Conversely every constituent occurs by faithfulness of the algebra action, and a field of degree $e$ contributes $e$ characters. The sum of these degrees is bounded by the dimension of the quotient. Take one field model for each degree on both sides, identifying it by one ordered isomorphism with the required components and then using all its embeddings. No preferred primitive multiplicative generator is needed.

For instance if $D$ is cyclic and its image on $R/\Phi(R)$ consists of a single repeated scalar character, the label set has one letter for that character. Counting a permutation of the repeated copies would introduce an extra factorial. Matching the one letter is necessary, and testing the module and bracket below retains the full multiplicity information.

For any trial permutation comparison pair all character evaluations and the arrows $j,j'$ in a common product. Require equal images and write the resulting maps as $k:B\to V$ and $k':B'\to V$. This includes testing the prescribed arrows and does not assume that $V$ decomposes according to the slots in the product. Its primary decomposition is enough. For each generator $d$ of $D$ choose $d'\in D'$ over $k(d)$, possible by primary decomposition. The induced action on $K'$ is independent of the lift. The ratio of two choices acts trivially on $R'/\Phi(R')$ by the full set of characters and on $K'/R'$ by abelianness. Its action on $K'/\Phi(K')$ therefore belongs to a block unitriangular $p$-group. The kernel on that Frattini quotient is a $p$-group by free action on all tuples lifting a fixed basis. The simultaneous kernel consequently meets the image of $D'$ trivially.

To justify the kernel assertion explicitly, the image of $R'$ in $K'/\Phi(K')$ is a quotient of $R'/\Phi(R')$, and the quotient by that image is a quotient of $K'/R'$. Triviality on the two parts makes the matrix block unitriangular. For the automorphisms acting trivially on $K'/\Phi(K')$, fix a basis and consider all its ordered lifts to $K'$. Every lift generates by the Burnside basis theorem. The kernel acts freely on this set, whose size is a power of $p$, so the kernel is a $p$-group. This argument includes $R'=1$ and $K'=1$.

\subsection{Lie operations with a varying class bound}

The effective Lazard correspondence~\cite{CDV} supplies the equivalence in class $c<p$. Uniform size in growing $c$ needs an extra argument. Write $p^e=|K|$. For scaled inputs $x^t,y^t$ start at homogeneous degree $d=1$ with their product or at $d=2$ with their group commutator in the convention $x^{-1}y^{-1}xy$. In logarithmic coordinates the leading term is $t^d A$, with $A=X+Y$ or $[X,Y]$. At step $i>d$ replace the preceding word $w(t)$ by
\[
 w(t)^u w(\lambda t)^v,\qquad
 u+\lambda^d v=1,\quad u+\lambda^i v=0 \pmod{p^e},
\]
where $\lambda$ has order at least $c$ modulo $p$. Test the residues from one through $\min(p-1,1+\sum_{1\le j<c}j)$. At most $\sum_{1\le j<c}j$ nonzero residues have smaller order by the root bound for $X^j-1$. When all residues are tested, cyclicity and $c\le p-1$ guarantee success. The determinant is a unit. In the truncated product law, brackets involving only multiples of $A$ vanish, while brackets involving an error have degree at least $i+d$. This cancels exactly the required term. Homogeneous coefficients through degree $c$ have denominators prime to $p$ and terms of greater Lie degree vanish. The induction is formal, so it does not require uniqueness of polynomial functions on a finite set. Store the values at $\lambda^j$ for $0\le j\le c-i$ at stage $i$. There are quadratically many entries. In class one use the original abelian law and zero bracket.

Increase the additive span of generators by brackets until closed. Strict insertions at least double its order. The final span is a subgroup for the product law, because division by integers prime to $p$ on it is multiplication by suitable integers. It is therefore the whole underlying Lie ring. The correspondence is functorial on the quotient maps and external actions in the preceding construction. This reduces the entire local problem to additive diagrams of elements, homomorphisms and biadditive tables. No claim about general presentations or rings of coefficients is needed.

One may use $c=\nu_p(|K|)$ as the upper bound on class and skip a trivial $K$. To make the interpolation precise, write the logarithm of the current word as a formal polynomial in the scaling parameter in the free truncated Lie ring over the localization of $\mathbb Z$ at $p$. At the start of step $i$, it has leading term $t^d A$ and all other terms have degree at least $i$. Work modulo $p^e$ in the coefficients. The linear terms of the Baker--Campbell--Hausdorff product have coefficients $u+\lambda^d v$ and $u+\lambda^i v$ at the two relevant degrees. Commutators of multiples of $A$ vanish. All remaining commutators contain an error and hence have degree at least $i+d$. Since $0<i-d<c$ the scalar $\lambda^i-\lambda^d$ is a unit. At the initial stage one stores the evaluations up to exponent $c-d$ and at the final stage needs only $t=1$. This proves the asserted polynomial circuit bound for addition and bracket. The equivalence used here is the Lazard correspondence~\cite{Lazard,CDV}. The circuit bound follows from the interpolation, without the need to expand the universal formulas as lists of terms.

With these operations in hand, apply the abelian algorithms to maintain additive coordinates on the subgroup generated by the current list. Test brackets of generators by additive membership, since bilinearity then suffices. Every successful enlargement at least doubles the order. The final list gives a Smith presentation of the additive group, and evaluating brackets on its chosen cyclic generators gives the table. Automorphisms induced by $T$ and $D$ are computed as maps on these same coordinates, as is the projection onto $P$.

\subsection{Assembling the tests}

The local comparison must preserve the bracket on the Lie ring of $K$, the named operators for $T$ and for the chosen pairs $d,d'$, the quotient arrow onto $P$, and $k_p:P\to V_p$ with $V_p$ fixed pointwise by its marked generators. Every solution induces an isomorphism $a_p:P\to P'$ intertwining $T$ by surjectivity of the quotient arrow. If all local tests succeed, their $a_p$ combine to a $T$-equivariant $a:B\to B'$ with $k'a=k$. On each $D$ this actual $a$ induces exactly the tested operators by independence of the lifts. Hence the local solutions extend to equivariant comparisons $E_p\to E_p'$ over this one $a$, and assemble by the fibre product. In particular arbitrary chosen lifts need not themselves respect any relations.

Conversely a global comparison gives the labels and all local comparisons after complement alignment. Thus the accepted permutations for fixed $f$ are precisely the image of its comparison fibre, a coset or empty. The accepted $f$ are precisely the projection of the full configuration comparison set, again a coset or empty. Applying the permutation selector and the joint small-layer theorem in this order is justified. Counting arbitrary successful auxiliary choices in place of those two decision bits would introduce uncontrolled factors.

The first local diagram has additive groups underlying the Lie ring of $K$, the abelian group $P$, and the common group $V_p$. It has the bracket at the first vertex, operators on that vertex for the fixed generators of $T$ and $D$, the arrows onto $P$ and from $P$ into $V_p$, and the marked generators of $V_p$. The second uses $K',P',V_p$ with corresponding data. This is exactly an instance of Theorem~\ref{additive}(2). Here $V$ is the common image, so $P$ surjects onto $V_p$ by primary decomposition. The marks fix this image pointwise, as required for the equality of the paired evaluations.

We spell out the two projections. A configuration consists of the group and the marked subgroups $N,L,T$. Isomorphisms preserving these marks form an empty set or a translate of the automorphism group of the source configuration. Their restrictions to $U$ are an empty set or a coset, by taking ratios of restrictions. For a fixed such restriction, the remaining comparisons of $L$ intertwine the two actions. They form a coset under the subgroup of source automorphisms preserving both actions with $U$ fixed pointwise. The induced permutation on distinct geometric characters is functorial by inverse pullback. Adjustment of a local complement acts trivially on those labels and on $B$. Thus the accepted permutations are exactly the image of the remaining comparison coset under this functor. One may use the permutation selector for these labels and the small-prime instance of Theorem~\ref{mainlift} for $U$ with the additional predicate supplied by the label decision. The homomorphism to the trivial group is sufficient in that application, since $U$ is solvable and has only small primes. This order of operations has a constant number of signed substitutions, independently of the number of distinct primes and layers.

All preparations use polynomially many operations on the supplied groups, their fixed section coordinates and explicit semidirect products. In particular after any quotient step the input to the next selection is a newly evaluated list. There is no iterative nesting of the entire lifting predicate. If $L=1$ only the small-group test is needed. On valid lists which generate a nonsolvable group, the independent solvability factor vanishes. Subject to the additive assertion this proves Theorem~\ref{mainsolv}. \hfill$\square$

\section{The two matrix selection problems}\label{field}
Here we begin the proof of the additive assertion. Each named vector space is over a finite field in explicit coordinates. Dimensions, including the number of spaces, are charged in unary, and the field arithmetic has polynomial cost. Every algebra of endomorphisms considered below is unital and respects these named spaces. An algebra given by a basis is checked by linear algebra. Our notation $A^\times$ always refers to its entire unit group.

\begin{result}[Finite-field comparison]\label{matrix}
Let $G=\prod_i\GL_{n_i}(k_i)$, with $X$ promised empty or $gH$ for $H\le G$. Let membership in $X$ be available. In each of the following two cases $[X\ne\varnothing]$ is available.
\begin{enumerate}
\item All characteristics are polynomially bounded. There is no separate subgroup predicate.
\item All $k_i=k$ are the same field of arbitrary binary characteristic $p$. A subgroup $H$ with available membership is given even on empty instances. For every commutative reduced $k$-subalgebra $A\subseteq\prod_i\operatorname{End}_{k}(k^{n_i})$ with unit and every $r\in G$, the quantities
\[
 |H\cap A^\times|,\quad[H\cap rA^\times\ne\varnothing],
 \quad [X\cap rA^\times\ne\varnothing]
 \tag{1}
\]
are available by fixed procedures, uniformly in $A,r$.
\end{enumerate}
\end{result}

A field can be given by a dense monic irreducible polynomial over the prime field. In both assertions the coset set is specified by the test. In particular a positive instance need not supply a coset representative. We take $n=\sum_i n_i$ and discard zero spaces. Empty products are trivial and can be handled separately.
\subsection{Elementary field operations}

Complete sorted factorizations of integers and finite-field polynomials may be included as unique transcripts. Check products, multiplicities, primality~\cite{AKS} and irreducibility. For a degree-$s$ monic polynomial over a field of size $Q$ the latter test is divisibility into $X^{Q^s}-X$ and coprimality with $X^{Q^{s/r}}-X$ for primes $r\mid s$. Modular powering suffices. In a reduced commutative finite algebra, the $Q$-power fixed subspace has one ground-field coordinate per factor. Simultaneously splitting multiplication by its echelon basis separates these field factors. We always order subspaces by their reduced echelon encodings.

To check reducedness one can test injectivity of the ground-field Frobenius on the algebra. A nonzero nilpotent gives a nonzero vector killed by some iterated power, and conversely a kernel element is nilpotent. The fixed-space splitting above can be performed by factoring characteristic polynomials of multiplication operators. All factors are linear for those operators. Their common eigenspaces are exactly the primitive components since the full fixed space separates them. A finite reduced commutative algebra is a product of fields, for instance by the Chinese remainder theorem after observing that its nilradical vanishes. We use standard facts about finite fields as in~\cite{LN}.

\subsection{Recovering a primary span}

In the single-field case let $K=H\cap A^\times$. One can recover the span of $K$, or the span of its unique $a$-primary subgroup $K_a$ for any prime $a$, using only the first quantity in (1). More generally, for $A_0\subseteq A$ a given unital subalgebra one can recover $A_0[K_a]$. To do this guess a unital subalgebra $C$ between $A_0$ and $A$. Require that the $a$-parts of $|H\cap C^\times|$ and $|K|$ agree. This exactly says $K_a\le C^\times$. Require failure of this equality on every maximal proper subalgebra of $C$ containing $A_0$. These tests characterize $C=A_0[K_a]$ uniquely. For the whole group use the same test with full orders and take $A_0=kI$.

The maximal proper subalgebras have a polynomial list. For a product of fields, shrink one factor to a maximal proper subfield or identify two isomorphic factors by one of their field isomorphisms. Indeed a projection with proper image gives the first containment. With all projections surjective, the putative subalgebra is itself a product of fields and each projection factors through one of them by an isomorphism. Unless all factors are independent two projections use the same factor. This gives the second containment. The stated operations are maximal by the same description. Subfields use Frobenius fixed spaces. To obtain an isomorphism of equal-degree fields split their tensor product over $k$ and take either inclusion into one ordered field component, inverting one inclusion. All the others follow by Frobenius. An algebra basis has polynomial encoding, and guessing the unique correct answer with signed tests gives each output bit.

\subsection{Field units in bounded characteristic}
For part (1) of Theorem~\ref{matrix}, restrictions to translated products of field units are themselves coset tests in abelian groups. We explain why the available data in this case include an actual point of each nonempty translated intersection.

For a field $E$ of degree $s$ over $\mathbb F_p$, take a field generator $\alpha$ over $\mathbb F_p$. One deterministic choice uses, for every maximal prime-power divisor of $s$, an element of that degree and adds these elements. Choose it in the corresponding subfield outside the unique maximal proper subfield by linear algebra. If a Frobenius power fixes the sum, its difference on each summand is in the intersection of its field with the compositum of the other fields, hence in $\mathbb F_p$. A nonzero difference there requires the order of that automorphism on the summand field to be divisible by $p$, possible for at most one summand. The differences sum to zero so all vanish. This proves generation. For $s=1$ use the ground field itself.

Take the least positive $d$ with $p^d>s^2$. If $d\ge s$, list all nonzero elements of $E$, since $p^s\le p^d\le p s^2$. Otherwise list all nonzero values at $\alpha$ of monic degree-$d$ polynomials over $\mathbb F_p$. They generate $E^\times$ by Lu, Wan, Wang and Zhang, Lemma 7 and Theorem 8~\cite{LWWZ}. Indeed their smaller set of primary polynomials already suffices under $s<p^{d/2}+1$. This is the only input of a character-sum estimate. The cost is polynomial in $p,s$, so is polynomial in the specified input size when $p$ is polynomially bounded. Orders follow by powers using a certified factorization of $|E^\times|$. For $A$ a product of fields use each list in its own component with ones elsewhere. Apply the solvable selector of Section~\ref{sel} to any translate test on $A^\times$.

All groups in the list are given as subgroups of based fields, so one can use the generated abelian case of Proposition~\ref{coordinates} and Lemma~\ref{chain}. Alternatively the product of the cyclic groups of the generator orders maps onto the product of unit groups by evaluation, and a coset test pulls back to a coset there. For a subgroup test the image order is the pulled-back order divided by the known kernel order of this evaluation. Tests across distinct field factors must be simultaneous. For example a diagonal subgroup of order $31$ in $(\mathbb F_{32}^\times)^2$ would give the spurious order $31^2$ if separate projection orders were multiplied.

\subsection{The graded image in arbitrary characteristic}\label{graded}

Fix a flag on each vertex, a splitting, the group $B$ preserving the flags, and its projection $\pi$ to the graded product of general linear groups. Write $U=1+J$ for its block unitriangular kernel, $J$ the strictly flag-raising algebra. Set
\[
 K=H\cap U,\qquad Q=\pi(H\cap B).
\]
We prove that membership and the order and translate tests of (1) for $H$ give membership and the corresponding subgroup tests for $Q$. This also works for the zero-length filtration with $U=1$.

\subsubsection{Unitriangular calculations}

Order strict upper matrix entries by increasing distance from the diagonal, omit forbidden entries and refine them into prime-field coordinates. Each digit is additive on elements with all earlier digits zero. A cross term in multiplication uses smaller distances. A subgroup has a unique pivot list with one row per occupied leading position, leading digit one and later pivot digits zero. To obtain this description normalize leading digits by powers, then clear later pivots by right multiplication. The first difference between two reduced rows would give a subgroup element at a missing pivot. Membership is checked by clearing leading digits by left division and requiring identity remainder. Check $p$-th powers of rows and commutators with later rows by sifting into the later list. By descending induction the later products then form a group normalized by the current row and the current row increases the order by exactly $p$. The same clearing gives one reduced member per right coset. With supplied generators insert missing pivots from nonzero sift remainders and close under the power and commutator checks. Every insertion increases the pivot count. Powers throughout use binary exponents.

Obtain the canonical code of $K$ by signed summation over chains of subgroups inside $K$ with sign by length, testing the pivots by membership. Filter on the first term's code. Appending or deleting $K$ proves that every bit is available. Membership of $a$ in $Q$ follows by testing $H\cap \widehat a U$, where hats indicate block diagonal lifts. Guess $h$ in the intersection and require $\widehat a^{-1}h$ to be reduced in its right $K$-coset. There is one surviving representative exactly when a lift exists.

We need one further elementary operation. For supplied subgroups $K,C$ of $U$, canonically reduce $u$ modulo $K u C$. Act by $(k,c):u\mapsto kuc^{-1}$. At a current matrix fix the group preserving its earlier digits. Its displacement on the next digit is additive because left and right unitriangular multiplication preserves the first nonzero digit of a difference. If this homomorphism is nonzero, any nonzero generator image allows one to set the digit to zero. Otherwise retain its forced value. Continue with the kernel. To obtain the kernel in an ordered pivot list use the last row with nonzero image, clear earlier images by right multiplication by powers of that row and delete it. Distinct surviving leading positions give distinct products, and their number equals the kernel order. The resulting list suffices at the next step. Since the acting group preserves the filtration on differences, the prefix stabilizer acts transitively on the orbit elements with the chosen prefix. This proves by induction that the result is the unique lexicographic minimum, even for a large binary prime. The argument applies to the product of two unitriangular groups by using separate blocks.

\subsubsection{A family with a unique maximum}

Fix a graded unital commutative reduced algebra $A$ and identify $T=A^\times$ with its block diagonal lift. Write $S=Q\cap T$. For $u\in U$ define
\[
 S_u=\{t\in T:utu^{-1}\in H\},\qquad C_u=C_U(S_u).
\]
We can determine $|S_u|$ and $k[S_u]$ by the primary span calculation on the conjugate algebra $uAu^{-1}$ and conjugating back. The centralizer $C_u$ is one plus the space of elements of $J$ commuting with that span. For generators refine the intersections with the powers of $J$ into prime-field steps and use one plus each basis lift. Each step modulo deeper terms is additive, so successive cancellation proves generation.

The two crucial properties are
\[
 \text{some }S_u=S,\qquad
 S_u\le S_v\quad\Longleftrightarrow\quad v\in K u C_u .
 \tag{2}
\]
For the first, take a complement to $K$ in the inverse image of $S$ inside $H\cap B$. More precisely $K$ is a normal Sylow $p$-subgroup there and $S$ has order prime to $p$. The complement is conjugate by $U$ to $S$ in $U\rtimes S$. For the second, the two lifts of $S_u$ given by $u,v$ are complements to $K$ in its inverse image whenever $S_u\le S_v$. They are conjugate by $K$. Since conjugation by $K$ does not change their projections and each lift projects bijectively, the conjugacy is pointwise over $S_u$. Hence $v=kuc$ for some $k\in K,c\in C_u$. The converse is direct.

Here is a proof of the complement facts used in (2). For a finite group with normal $p$-subgroup $P$ and quotient $D$ of order prime to $p$, induct on $|P|$. For $P\ne1$ choose the characteristic elementary abelian subgroup $E$ of elements of order dividing $p$ in the center of $P$. First split modulo $E$ and pass to the inverse image of the complement. For an extension of $D$ by $E$ choose a section with additive factor set $f(g,h)$. The section induces the $D$-action on $E$. The associative law gives
\[
 f(g,h)+f(gh,t)=g f(h,t)+f(g,ht).
\]
Averaging in $t$ gives $f(g,h)=b(g)+g b(h)-b(gh)$ with $b(g)$ the average of $f(g,t)$. Subtracting $b$ from the section splits the extension. For conjugacy, first align the two complements modulo $E$ by induction. Within their common inverse image the difference of the two sections is a crossed homomorphism $d(gh)=d(g)+g d(h)$. Averaging gives $d(g)=w-gw$, so conjugation by an element of $E$ aligns them.

Retain exactly the $u$ equal to the canonical minimum of $K u C_u$. Equality of $S_u,S_v$ gives the same centralizer and the same double orbit. Consequently there is at most one retained $u$ per subgroup. One must not assume that every smaller $S_u$ has a retained representative, since reducing $u$ may enlarge the subgroup. But if $S_u=S$, (2) forces every member of its double orbit to give $S$ as well. Hence the retained family ordered by (2) has a unique maximum, with a unique code $u_*$. Strict inclusion is decided by (2) and the orders. In particular testing inclusion does not require generators of $S_u$.

Sum over nonempty strict chains of retained codes with sign by number of strict inclusions. Appending or deleting the maximum cancels all chains except its singleton. Filtering on a bit of the first code gives that bit of $u_*$. This provides $|Q\cap T|=|S_{u_*}|$ and its span, with polynomial branch size because a strict inclusion at least doubles the subgroup order.

\subsubsection{Translates}

Put $T_* = u_* T u_*^{-1}$. To decide $Q\cap aT\ne\varnothing$, guess $r\in B$ with $\pi r=a$ and test $H\cap rT_*\ne\varnothing$ by (1). These $r$, if present, constitute precisely one \textbf{left} $K$-orbit. Indeed if $h\in H\cap B$ has $\pi h=a t$, take $r=h u_* t^{-1}u_*^{-1}$. Conversely any valid $r$ gives such an $h$. If $h,h'$ work, the ratio $(\pi h)^{-1}\pi h'$ belongs to $S$ and has its lift in $H\cap T_*$. Therefore $h'=k h c$ with $k\in K,c\in H\cap T_*$. Removing their unique right factors to project to $a$ gives $r'=k r$. Require $r\widehat a^{-1}$ to be reduced for left multiplication by $K$. The single surviving representative gives the exact answer bit.

This proof uses only the original subgroup tests, the order tests in (1) and a bounded nesting of signed filters. In particular it handles an arbitrary unipotent extension without imposing equations on its successive action on the comparison data.

For left reduction of an element $y$ by $K$ one may invert, reduce $y^{-1}$ on the right, and invert again. Left reduction is the appropriate operation after removing a right factor of $T_*$.

\section{One code per subgroup and per right orbit}\label{codes}
First take the single-field case and suppose the subgroup test is supplied. We give the changes for the other case before using the final count. A prime $a$ will be called small if it is at most $\max(n,2)$, and large otherwise. This cutoff is independent of the Hall construction. The defining prime is $p=\operatorname{char} k$, whether small or large. Write $q=|k|$.

We need counts over $a$-subgroups of a tested subgroup $D\le G$. When $a=p$ or $a$ is small, we encode every such subgroup by generators in a larger group with an intrinsic system of digits. Here intrinsic means determined by the subgroup in the supplied coordinates. A change of its generating list has no effect on the code. Equivariance of the chosen bases under conjugation is unnecessary. For large nondefining primes only a family including all the Sylow subgroups is needed.
\subsection{The two explicit digit cases}

For $a=p$, a generated $a$-group has an intrinsic filtration by taking the common fixed space and repeating on the quotient at every vertex. Each nonzero quotient has a nonzero fixed point by orbit counting. Use deterministic echelon bases and complements. Verify a proposed subgroup by the unitriangular pivot code in these bases, then recompute the bases. To reduce $g$ on the right by the full ambient unitriangular group, process the adapted input columns in order. Subtract earlier columns to clear the first independent rows of the previous column space. This chooses the unique reduced matrix $r$ in that orbit. Clear the subgroup pivots in $r^{-1}g$ by right multiplication. This selects exactly one member per right subgroup orbit.

For $a\ne p$ of polynomial size the following construction gives the same operations. Let $s$ be the dimension being used and $c=\max_{1\le i\le s}\nu_a(q^i-1)$. If $c=0$ only the trivial subgroup occurs. Otherwise adjoin a root of the first certified irreducible factor of $1+X+\cdots+X^{a-1}$, then successively of $X^a-\zeta$ for the preceding root $\zeta$ up to order $a^c$. Use residue-class coordinates and ordered bases. The new root generates the preceding ones by powers. Hence the total degree is at most $s$, since $a^c\mid q^i-1$ for some $i\le s$. This field $L$ splits all individual group operators and supplies a generator of the scalar group of order $a^c$.

On each vertex split the span algebra of the proposed group into its absolute isotypic spaces over $L$. Indeed over the closure the image is a product of matrix algebras by semisimplicity. Traces on individual simple modules distinguish the types, by evaluation on a matrix unit in one factor. Since all group eigenvalues lie in $L$, these traces lie there and Frobenius fixes each central projector. Split the center by Section~\ref{field}'s field operations.

On an isotypic parent with stabilizer $J$ and simple dimension greater than one, a central element of order $a$ in its nontrivial projective image lifts to a nonscalar operator spanning a conjugation eigenline with eigenvalues of conjugation in the $a$-th roots. Compute all such lines in the \textbf{span algebra} of the parent action by successive intersections with the possible eigenspaces for each generator. The simultaneous spaces at every stage sum directly. At completion each nonzero space is a line by the intertwining lemma for the simple module and its character twist, since the span acts identically on the multiplicity copies. Select the first normalized nonscalar line whose operator splits over $L$. Such a line exists by the lift. The $a$-th power is scalar, and the nontrivial conjugation character permutes its $a$ eigenspaces transitively by cyclic rotations. The stabilizer of a child acts isotypically with simple dimension divided by $a$. A proper nonzero invariant subspace on one simple eigenspace would give a proper submodule by summing its translates.

At each transitive level choose its first parent by echelon encoding. Order its children cyclically by multiplication of eigenvalues by the designated primitive $a$-th root, transport to every parent and normalize by the least rotation. Transport ambiguities act by rotations. At scalar leaves transport one echelon basis from the first leaf, dividing the whole transported basis by the $a$-primary part of its first nonzero entry. This part is obtained by the Chinese remainder exponent on $L^\times$. Transport ambiguity at a leaf is scalar of $a$-power order, so these choices are intrinsic.

The verified subgroup lies in the group of independent node rotations and leaf scalars of order dividing $a^c$. Read rotations parent before child, then leaf scalar digits from low to high. On the kernel of earlier digits each next digit is additive. For a scalar with $i$ lower digits zero raise to $a^{c-i-1}$ and compare the $a$ possible values. Lifts of digits use the specified rotations and scalar powers. The pivot procedure of Section~\ref{sel} thus applies. Verify the proposed full regular trees, bases, ambient forms, rationality of subgroup rows, powers and commutators and recompute the intrinsic data from the rows. Parent stabilizers use orbit traversal on at most $s$ spaces, taking generator-edge differences of chosen transporters, which generate by telescoping. Compress these lists by the verified ambient pivots. Reject overflow. All computations have polynomial bounds.

To reduce a comparison on the right by this overgroup, express its source columns in the leaf bases. Normalize each leaf tuple by the primary part of its first nonzero coordinate. Minimize under rotations from the bottom up by minimizing children and taking the least cyclic rotation of their lists. This yields an actual matrix $r$ in the overgroup orbit. Clearing the subgroup pivots of $r^{-1}g$ as before selects a rational representative, because it differs from $g$ by a rational subgroup element. All subgroup inclusion and normalization tests use generators and sifting. In each case the digit rule follows by deleting the common prefix on the left, then using additivity in the remaining kernel. No global normality of all levels is needed.

\subsection{Verification and size details for the tree construction}
Several choices in this construction would cause multiplicities if included as independent guesses. We record how to remove them.

\paragraph{Splitting.}
The power $a^c$ has polynomial bit length, and each factorization in the tower has degree at most $a$. Each eigenvalue of an $a$-element has degree at most $s$ over the original field, hence order dividing some $q^i-1$ with $i\le s$. The tower contains all roots of unity of the required orders. The isotypic decomposition uses the semisimple group algebra in characteristic different from $a$, and the usual description of simple matrix blocks~\cite{CR}. Two nonisomorphic absolute constituents have different traces on at least one group element, since otherwise they would agree by linearity on their common image algebra and hence on each matrix unit. Individual traces are sums of eigenvalues in $L$. A trace on the whole ambient module could lose this information through a multiplicity divisible by the characteristic.

\paragraph{Line selection.}
A nonzero simultaneous eigenoperator in the span of the parent group is invertible on the simple block, since its kernel and image are invariant. For a nontrivial conjugation character, its $a$-th power commutes with the group and is scalar there. Over $L$ the splitting check factors its characteristic polynomial, accepting only linear factors. The projective central element gives an operator having this property, and multiplying by a scalar to normalize a coefficient preserves splitting. When following a family of conjugate parents, make this choice once at the selected parent. Transport to the others by any group elements taking the selected parent to them. The ambiguity belongs to its stabilizer and preserves the cyclic ordering up to rotation. One must avoid choosing unrelated eigenlines inside conjugate parents.

\paragraph{Tree automorphisms.}
Each node has either no children or exactly $a$ children in its transitive component. A group element taking one parent to another respects the transported cyclic orders up to rotation. At a terminal node, two bases transported from the selected leaf differ by a scalar whose order divides $a^c$. After normalization the ambiguity vanishes, and the actual group acts between the normalized bases by such scalars. Consequently the projected group is contained in the product of the stated tree groups. There are at most $s$ leaves, each a nonzero subspace in a direct sum. The number of internal nodes is at most the leaf count. Tree coordinates include one rotation at each internal node and $c$ scalar digits per leaf. With digits of a subtree rotation assigned at its source, multiplication on the right by an element with all earlier rotations zero fixes the source node at the next rotation. This is precisely the prefix rule of Section~\ref{sel}.

\paragraph{The verification order.}
Guess the subspaces, cyclic lists with least chosen origins, normalized leaf bases and the reduced pivots. Check dimensions, direct sums, and the regular rooted tree structure. Verify that the pivot rows describe elements of the prescribed tree group by block transport and a scalar test, and belong to the original field. Test powers and conjugates among these rows before using them as subgroup data. Their generated group is then available in the guessed ambient digits. From those generators reconstruct the entire intrinsic list of subspaces, orders and bases. Compare it literally with the proposed list. For the reconstruction, a stabilizer of a node is a stabilizer of one subspace in its orbit. Orbit traversal gives a list of Schreier generators by taking the transporter differences along each edge. Compress by sifting in the verified group, or compute a stabilizer directly by traversing the orbit from the original generators. Orbit and stabilizer work is performed for at most linearly many nodes. The orbit sizes, too, are at most $s$. On malformed guesses all scans have these explicit cutoffs. For the trivial projection with $c=0$, take the trivial ambient group and no pivots.

\paragraph{Comparison orbits.}
In taking the minimum of $gW$, for the proposed tree overgroup $W$, the columns at each leaf are a tuple. Divide the entire tuple by the $a$-part of its first nonzero entry. It now depends only on the scalar orbit, because this projection to the primary part is a multiplicative homomorphism. The independent choices in distinct child trees and the allowed cyclic rotations prove by induction that the bottom-up minimum belongs to $gW$ and is constant on $gW$. For a subgroup $S$ with the verified pivots, changing $g$ to $gs$ leaves this minimum $r$ fixed and changes $r^{-1}g$ by the right factor $s$. Clearing the pivots in this latter group therefore chooses exactly one matrix of $gS$. The same argument applies to the defining prime with unitriangular $W$.

\subsection{The large nondefining prime case}

When $a>n$, $a\ne p$, every $a$-subgroup is abelian. The preceding projective central element argument over the closure forces a nonlinear simple dimension to be at least $a$. For a tested subgroup $D$ of the ambient group use an algebra code for a restricted family of subgroups, defined by
\[
 C=k[T],\qquad T=(D\cap C^\times)_a .
\]
Guess a commutative reduced algebra in echelon form. Section~\ref{field} verifies the span and order from section sizes. Every Sylow group occurs by using its span and maximality. Inclusion of these groups is equivalent to inclusion of algebras, by taking primary parts in the reverse direction. Inside $D$ normalizing the algebra is equivalent to normalizing its coded subgroup.

For a flag of such groups beginning at $T$ write $J_F$ for the intersection of their normalizers in $D$. The group $K_C=D\cap C^\times$ centralizes all the flag algebras. Count $J_F/K_C$ by guessing the subspace $gC$ in echelon form. Construct an invertible reference $r$ by summing over primitive idempotents $e$ of $C$ the first nonzero basis product $u e$ of the proposed subspace. For a genuine $gC$, $g^{-1}r$ is a unit in every component. Check invertibility, equality of the space to $rC$, normalization of all flag algebras by $r$ and feasibility in $D\cap rC^\times$. Two successful elements of $D$ give the same space exactly when they differ on the right by $K_C$. Multiply by the explicit $|K_C|/|T|$. The identical argument with $X$ in place of $D=H$, omitting normalization, counts right $T$-orbits of comparisons. All multipliers are binary integers applied by tags.

An algebra generated by commuting semisimple operators is reduced because over a splitting field it sits inside the diagonal matrices. Conversely a valid algebra code determines its subgroup by the primary part of the intersection with $D$, even though no generators are supplied. The family of codes is stable under conjugation by $D$. To test strict inclusion of two codes it suffices to test strict inclusion of subspaces, as both primary groups are obtained inside abelian groups. If a smaller algebra is contained in a larger one then every unit of the former is a unit of the latter. In the reverse direction use the span property.

\subsection{Normal-chain cancellation}

For an $a$-subgroup $T\le D$ use flags $F=(T=T_0<\cdots<T_b)$ with all terms normal in the last. Give a flag weight $(-1)^b[J_F:T]$. Its conjugacy orbit under $N_D(T)$ has unsigned total $[N_D(T):T]$. Use Steinberg's matching, Proposition 3.1~\cite{Steinberg}. If the last group is not Sylow in $J_F$, append a Sylow group of $J_F$ containing it. This is well-defined on orbits by Sylow conjugacy. If the last group is Sylow in $J_F$ and $b>0$, remove it. It must still be Sylow in the preceding joint normalizer, since any larger $a$-group there containing it gives a strictly larger normalizer of it in $J_F$. Deletion therefore inverts appending. In the restricted abelian family an ambient Sylow group containing the final term centralizes all terms. Thus all Sylow groups of $J_F$ are ambient Sylow and coded. Only the singleton with $T$ Sylow survives by the same normalizer argument. Summing over coded $T$ of order $a^j$ gives the signed sum
\[
 A_{a,j}(D)=[j=\nu_a(|D|)]\,|D|/a^j .
 \tag{3}
\]
For $D=H$ an additional independent decoration by a right $T$-orbit on $X$ gives the square of this answer on positive instances and zero otherwise.

Every flag consists of \emph{actual} subgroups. In the explicit cases verify normality in the last group by conjugating generators. Guess a member $g$ of $D$ normalizing every term, in the unique reduced form for $gT$. This realizes the integer $[J_F:T]$. For the large nondefining case use the subspace construction above. Normality of all the terms in the last one is then automatic. A comparison orbit, when required, is a second independent choice. Orbits of flags enter only in proving the identity. The verifier makes no Sylow choice in the append operation.

To see the unmatched term directly, if $T$ is not Sylow in $D$, take an $a$-subgroup $P$ properly containing it. In any finite $a$-group a proper subgroup has strictly larger normalizer, by induction after taking the center or by its action on cosets. Thus $T<N_P(T)$ and $T$ cannot be Sylow in its own normalizer in $D$. For a singleton with $T$ Sylow the sum over its conjugates is $[D:N_D(T)][N_D(T):T]=|D|/|T|$. This proves (3), including the case of $T=1$.

\section{One further count in the normalizer}\label{normalizer}
The integer normalization will need to know the order of a Sylow normalizer modulo its given subgroup, but only by a signed test with an explicit multiplicity.

For a large prime $\ell>\max(n,2)$ and a coded $P\le H$ of $\ell$-power order, we need (3) for $N_H(P)/P$ or rejection certifying that $P$ is not Sylow. When $\ell=p$, use the intrinsic fixed-space flag of $P$ with kernel $U$. Reject unless $K=H\cap U=P$, using Section~\ref{graded}. This is necessary because $U$ is a $p$-group containing $P$. On equality $H\cap B=N_H(P)$ since it normalizes the kernel, and the normalizer preserves the intrinsic flag. Use (3) on $Q$ by Section~\ref{graded}.

Otherwise set $N=N_H(P)$, $A=k[P]$, $D=H\cap A^\times$. Then $P\le D\trianglelefteq N$. For an inner prime $a=p$ or $a\le n$, conjugation on $M=\operatorname{End}_A(V)$ realizes $N/D$. Indeed the commutant of $M$ is $A$ by the product of field matrix algebras. Its dimension satisfies $n\le\dim_k M\le n^2$, by summing field degrees times squared multiplicities.

For membership of a candidate $\phi\in\mathrm{GL}(M)$ check that it fixes vertex projections and solve $rm=\phi(m)r$ on a basis of $M$. Seek an invertible solution by rank increases. If a lift exists the two semisimple modules are isomorphic. The kernel and cokernel of a partial intertwiner are then isomorphic by cancellation. Solve for equivariant projections to the kernel and a complement of the image. Sandwich a basis solution between them giving a nonzero map, possible by extending a kernel-to-complement isomorphism by zero. Adding it raises the rank. Reject failures and verify the final equations. All invertible solutions form $rA^\times$. Require normalization of $A$ and feasibility in $H\cap rA^\times$. This proves the image test. Use (3) in $N/D$ at index $j-\nu_a(|D|)$ with negative indices zero, multiplying by $|D|_{a'}/|P|$, where the subscript denotes the prime-free part. This is integral because $a\ne\ell$.

For $a>n$ outside the characteristic work in $N$ itself. Each $a$-group in $N$ centralizes $A$ by its permutation on the at most $n$ geometric primitive idempotents. Use the joint codes $C=A[T]$, $T=(H\cap C^\times)_a$ with $C$ commutative reduced. The span test in Section~\ref{field} applies and $H\cap C^\times\le N$. All Sylow groups of $N$ occur since the commuting semisimple operators diagonalize simultaneously. Inside $N$ group and algebra normalizers agree for these codes because $N$ normalizes $A$. Require also normalization of $A$ on each reference for the joint normalizer decoration. For $a\ne\ell$ divide the explicit multiplicity $|H\cap C^\times|/|T|$ by $|P|$, allowed because the intersection contains both commuting subgroups of coprime orders. For $a=\ell$ use index $j+\nu_\ell(|P|)$ with the ordinary multiplier. This gives precisely (3) for $N/P$. No further normalizer-order query occurs.

Here $V$ is the direct sum of the named spaces. The projections onto those spaces lie in $\operatorname{End}_A(V)$ even if they do not lie in $A$. Requiring that they be fixed makes the intertwiners preserve the named spaces. One can check before intertwining that $\phi$ is a unital algebra automorphism, by the multiplication table on a basis. To give the rank increase in detail, let $f$ be a current intertwiner, let $e$ be a module projection onto its kernel and let $e'$ be a projection onto a module complement of its image with kernel the image. Solve these linear conditions by requiring $e$ to be the identity on the kernel with image in it and, for $1-e'$, to be the identity on the image of $f$ with image there. A nonzero $e'be$ for any basis intertwiner $b$ gives $f+e'be$ of strictly larger rank. If none exists, an invertible intertwiner is impossible by the cancellation argument above.

For the large inner prime case, geometric primitive idempotents of $A$ span the split algebra. An $a$-subgroup of $N$ fixes them individually, so commutes with $A$. For a joint flag normalizer retain the outer algebra as an extra normalization test. In the orbit multiplier $|H\cap C^\times|/|T|$ the further division by $|P|$ when $a\ne\ell$ is applied exactly once. Applying it to every flag term would change the index calculation.

\subsection{Simultaneous treatment of several fields}

For the mixed-field assertion write the ambient group as $\prod_i G_i$, each factor acting on its own space over $k_i$. Increase the cutoff between small and large primes to the maximum of $2$, the total dimension and all characteristics. This is still polynomial. The extra small primes in Section~\ref{integer} use polynomially many factors. The large defining-prime case no longer occurs.

The rotation construction applies to any polynomially bounded prime outside the local characteristic, including one larger than the local dimension. In that case all irreducible constituents over the splitting field are linear and only the scalar leaves are needed. For a small prime $a$, project a proposed subgroup onto each factor by projecting its generators. Use the defining or rotation construction there according to the characteristic. In verification guess all these intrinsic structures first and verify \textbf{one} pivot list in the product of their ambient groups, concatenating the digit orders. Recompute the intrinsic structures from the projections of that list. A projection may be trivial. The first-difference rule is unaffected by concatenation. Reduce a right coset first in every ambient factor and then by the joint pivots. This accounts for all relations between the projections.

For a large prime use the tuple of algebras $C_i=k_i[\operatorname{pr}_i T]$. Put
\[
 K=H\cap\prod_i C_i^\times,\qquad T=K_a .
\]
The coordinates of Section~\ref{field} for the entire product give the order and translate tests in one signed calculation. To verify the span at $i$, shrink only that algebra to each of its maximal proper subalgebras and compare primary orders of the \textbf{joint} intersections. All Sylow subgroups still occur by maximality. Inclusion of algebra tuples and inclusion of coded subgroups are equivalent, and the normalizer identity follows by taking the primary subgroup of the joint intersection. Tuples of subspaces $g_i C_i$ now encode right $K$-orbits because equality forces the ratio to lie both in the ambient unit product and in $H$. Test feasibility jointly and use the single multiplier $|K|/|T|$.

Inside a large-prime normalizer, the action on the product of the endomorphism spaces over their respective fields has kernel the joint intersection $D$. Use separate intertwining equations followed by a single joint translate test. Small-prime codes work on the resulting product as above. At a large inner prime each projection centralizes the relevant algebra by the geometric idempotent argument. Use the tuple of joint algebras with the specified outer subalgebras, checking maximal subalgebras containing those outer subalgebras one component at a time. The two index shifts and explicit multiplicities in Section~\ref{normalizer} are identities of abstract group orders, so they apply verbatim to these joint groups. Thus no iterated oracle composition in the number of fields is needed.

\section{Converting the counts to one bit}\label{integer}
We detail the normalization to distinguish division by an explicit integer from division by a gap. The latter would not follow from the closure properties used in this paper. The ambient order is known from
\[
 |\GL_d(\mathbb F_q)|=\prod_{i=0}^{d-1}(q^d-q^i),
\]
and its sorted prime factorization is available. Use the enlarged cutoff of the preceding subsection for the mixed-field case.

Let $L$ be the bit length of $|G|$ from the general linear order formula. Let $\Pi$ be its prime divisors with $2$ added, $t=|\Pi|$, and $\Lambda$ the primes in $\Pi$ larger than the chosen cutoff. Assume $n>0$ since the trivial case is immediate. On a positive input write $h=|H|$, $r_a=\nu_a(h)$ and $u_a=h/a^{r_a}$.

For $a\in\Pi\setminus\Lambda$ take the twice-decorated sum in Section~\ref{codes} with label $j$. Call it $F_a(j)$. For $\ell\in\Lambda$ take labels $(j,v)$ where $v\mid|G|$ and $\ell\nmid v$. Sum over coded candidates $P$ of order $\ell^j$ with one comparison-orbit decoration and multiply per candidate by
\[
 \prod_{a\in\Pi}a^{\nu_a(v)}
    A_{a,\nu_a(v)}(N_H(P)/P).
\]
Use zero on rejection. By (3) the product is zero unless the quotient order is exactly $v$, and on a match equals $v^t$. Since $v$ is prime to $\ell$ this forces $P$ to be Sylow. Denote the result by $F_\ell(j,v)$.

All local sums vanish on negative instances. On positive instances each small prime has a unique surviving label $r_a$ of weight $u_a^2$. For a large prime put $v_*=[N_H(P):P]$ for a Sylow $P$ and $s=[H:N_H(P)]$. The only surviving label is $(r_\ell,v_*)$ of weight
\[
 s u_\ell v_*^t=u_\ell^2 v_*^{t-1}\equiv v_*^{t+1}\pmod\ell,
\]
since $u_\ell=s v_*$ and $s\equiv1\bmod\ell$. This includes $P=1$ when $\ell\nmid h$.

\subsection{A guessed joint label and its exact prediction}

A joint label $\lambda$ uses one label per prime, $0\le j_a\le\nu_a(|G|)$. Put $d=\prod a^{j_a}$ and $z_a=d/a^{j_a}$, and require $v_\ell\mid z_\ell$. The product $S_\lambda$ of the corresponding signed sums is supported on the true positive label, where its value is
\[
 m_\lambda=\prod_a z_a^2\prod_{\ell\in\Lambda}v_\ell^{t-1}
      =(d^2\prod_{\ell\in\Lambda} v_\ell)^{t-1}.
\]
Every $m_\lambda$ divides $M=\prod_{a\in\Pi}a^c$ for $c=L(1+(2+|\Lambda|)(t-1))$.

For small primes use the gaps $Z_a=(\sum_j F_a(j))^{a-1}$. For large primes use $Z_\ell=\sum_{j,v}\beta_\ell(v) F_\ell(j,v)$ where $\beta_\ell(v)$ is the least positive inverse of $v^{t+1}$ modulo $\ell$. These vanish on negative inputs and equal one modulo their respective primes on positive inputs. With $e_a$ the Chinese remainder idempotent for $a^c$ in $M$, take
\[
 B=\sum_a e_a(1-(1-Z_a)^c).
\]
Then $B\equiv1\bmod M$ on positive inputs. On a label compute $B_\lambda$ by substituting $z_a^{2(a-1)}$ and $\beta_\ell(v_\ell)z_\ell^2v_\ell^{t-1}$ respectively. The true label predicts the whole integer $B$. Therefore
\[
 B+\sum_\lambda S_\lambda
 \begin{cases}
 (1-B_\lambda)/m_\lambda & m_\lambda\mid 1-B_\lambda,\\
 0&\text{otherwise}
 \end{cases}
\]
is the required zero-one gap. The verifier divides only known numbers on the guessed label. Each summation guesses one index, and each product uses independent polynomially many witnesses. Chain lengths are bounded by the bit lengths of explicit ambient orders. The factors $c,t$ and the exponents on gaps for small primes are polynomial. Even the explicit label predictions have polynomial bit length since $\log_2 M\le c(L+1)$. Section~\ref{graded} uses a fixed number of nested signed operations for finding $K$, testing candidates, selecting the maximum and testing a translate. None calls this final construction. This proves Theorem~\ref{matrix}(2).

To finish Theorem~\ref{matrix}(1) one must handle the absence of a supplied $H$. In \textbf{each} local sum guess first its comparison decoration. For small primes or the defining prime this supplies an actual $x\in X$. For a large nondefining prime guess the algebra $C$ and comparison subspace and verify feasibility using Section~\ref{field} in the reference translate $rC^\times$. Its signed abelian selector also supplies an actual $x\in X$ by its unique surviving coordinate label. In either case test $h'\in H$ by $xh'\in X$. Complete all subgroup checks, including the exact span and the orbit multiplier. For a fixed legitimate comparison decoration the answer is independent of the chosen point since $x^{-1}X=H$. An empty intersection gives no contribution, and even a malformed trial is bounded by the stated polynomial cutoffs. Thus the hidden group need never be supplied. All section tests now follow directly from Section~\ref{field}. This completes the proof.

For example, if $H$ is trivial, every valuation is zero, every $v_\ell$ is one and every local weight on the true label is one. The Chinese remainder coefficients in the computation of $B$ need not themselves sum to the integer one. Their exact sum is known on the label, and the correction still produces exactly one. If $X$ is empty, a guessed comparison decoration has zero weight even before the missing subgroup test would be used. Hence the same formula gives zero on the whole negative input. These two cases illustrate why the congruences alone would be insufficient.

\section{Passing from vector spaces to additive groups}\label{primary}
We finish the proof of Theorem~\ref{additive}. We begin with the kernel of the residue map for an abelian $p$-group in cyclic coordinates. The cyclic \emph{length} is the exponent $a$ in the order $p^a$.

For $V=\bigoplus_a(\mathbb Z/p^a)^{n_a}$, a block from length $a$ to length $b$ has entries divisible by $p^{\max(0,b-a)}$. Equal-length diagonal blocks modulo $p$ give a ring map on endomorphisms since a round trip through another length vanishes modulo $p$. The map on automorphisms surjects onto $\prod_a\mathrm{GL}_{n_a}(\mathbb F_p)$ by diagonal lifts. Its kernel has the form $1+J$. Order digits of a block of $J$ at $p^t$ by increasing
\[
 2t-b+a .
\]
These weights are positive, add under composition of single digits and strictly increase on carrying. Thus $J$ is nilpotent, every $1+j$ is a unit and the first difference of two such matrices is preserved by left and right multiplication. Indeed the extra product with their difference has strictly greater minimum weight. Refine ties arbitrarily. This verifies all digit hypotheses, also in products of named vertices.

\textbf{Small-prime corollary.} For any product of automorphism groups of finite abelian groups in binary cyclic coordinates whose prime divisors are polynomially bounded, arbitrary polynomial-time recognizable empty sets or cosets have available nonemptiness. No separate test for the hidden subgroup is required. The same holds for subgroups with efficient recognition, including units of arbitrary finite unital rings given by additive presentations and multiplication tables.

\textbf{Proof.} Reduce all primary blocks simultaneously. For a projected element $a$ the fiber predicate on $U$ is $\widehat a u\in X$. Its solution set is empty or a coset $uL$ of a subgroup $L$. Guess a solution $u$ and a chain of subgroups inside $L$, testing each generator $v$ by $\widehat a u v\in X$. Require $u$ right reduced modulo the initial subgroup. The chain cancellation leaves one representative if nonempty. Over different primes every subgroup of the kernel splits as a product of its primary intersections by Chinese remainder powers. Use tuples of primary codes and one chain in their product, so the number of nested stages is independent of the number of primes. Apply the first assertion of Theorem~\ref{matrix} to projected membership. For rings embed units by left multiplication on the additive group, recover the proposed unit at $1$ and verify its multiplication table. A bijective left multiplication gives a unit by finiteness. $\square$

For precision, the weight calculation for $J$ uses the digits of $u-1$ for $u$ in the kernel. The upper bound on all weights is less than twice the maximum length. A term truncated in an intermediate block remains zero after any further composition by the divisibility condition. If two sums agree in all lower weights and first differ in one digit, adding a common matrix preserves that leading difference modulo $p$, because all carries into that digit are the same. Multiplication by an element of $J$ strictly raises the least weight of a difference. This proves the stronger invariance under both left and right multiplication needed below.

\subsection{A primary lifting argument}
In the single-prime case write $G$ for a product of general linear groups over the common residue field. We use the test (1) from Theorem~\ref{matrix}(2). We shall supply the data for it on a projected group.

Let $\rho:E\to G$ be an efficiently computable surjection with an efficient set section, efficient group operations and unique polynomial-length encodings. Suppose its kernel $U$ is a finite $p$-group for $p=\operatorname{char} k$, with the following coordinates. There are polynomially many prime-field digits with efficient encoding and decoding. Every string occurs once. Left or right multiplication preserves the first differing position of two strings and the difference there. The identity has zero digits. Let $H\le E$ and $X=\varnothing$ or $gH$ have available membership tests.

For every $T$ in (1) suppose there is an efficiently evaluated homomorphic lift $\tau:T\to E$. For every $u\in U$ put
\[
 T_u=u\tau(T)u^{-1},\qquad S_u=\{t\in T:u\tau(t)u^{-1}\in H\}.
\]
Suppose the following quantities are available for arbitrary $r\in E$ and $c\in U$.
\[
 |H\cap T_u|,\qquad |H\cap T_u\cap C_E(ucu^{-1})|,\qquad
 [H\cap rT_u\ne\varnothing],\qquad [X\cap rT_u\ne\varnothing].
 \tag{4}
\]

\textbf{Lifting lemma.} Under these hypotheses $[X\ne\varnothing]$ is available.

\textbf{Proof.} We recall the digit operations to make explicit their independence from the representation of the data. On the subgroup with earlier digits zero the next digit is additive. A subgroup has a unique triangular list with one representative at each occupied leading position, normalized to one there and zero at all later occupied positions. Clear later positions by right multiplication. Distinct reduced choices would first differ at a missing pivot, impossible by left division. Test a list by sifting $p$-th powers and commutators with later rows into the later list. Descending induction shows that the later subgroup is normalized by the current row and adjoining that row multiplies its size by $p$. Sifting uses successive left division, with powers by binary powering. For a subgroup given by membership, recover its list by summing over nonempty strict chains of subgroups inside it, signed by the number of inclusions. Test membership on generators and filter by a bit of the first list. Appending or deleting the whole subgroup cancels every chain except its singleton. Chain lengths are bounded by the digit count plus one.

In particular obtain $K=U\cap H$. For $Q=\rho H$, $Y=\rho X$, membership at $a$ is tested by guessing $h\in H$ or $X$ over $a$ and requiring $\widehat a^{-1}h$ to have zero digits at the pivots of $K$, where $\widehat a$ is the chosen lift. Each nonempty fiber is a single right $K$-coset, so the reduced choice is unique.

Write $C_u=C_U(\tau(S_u))$. Membership of $c$ in $C_u$ is exactly equality of the first two orders in (4). Indeed the second intersection is a subgroup of the first, and conjugating back by $u$ gives the required pointwise commutation. Thus the chain test also recovers $C_u$.

Given $K,C_u$, reduce $u$ canonically in $K u C_u$ by acting by $(k,c):v\mapsto kvc^{-1}$. At each digit the displacement on the subgroup preserving the chosen prefix is additive by the first-difference property. A nonzero displacement lets one set that digit to zero, otherwise it is forced. Continue with its kernel. In an ordered list with distinct leading positions choose the last row with nonzero displacement, clear earlier images by multiplying by powers of this row and remove it. Leading positions are preserved, so the products of the surviving rows with exponents from $0$ through $p-1$ are distinct and have the kernel size. This works in the concatenated coordinates of $K\times C_u$. All attainable elements with a chosen prefix form one orbit of the prefix stabilizer, proving canonical reduction.

Set $S=Q\cap T$. Then
\[
 \exists u\quad S_u=S,\qquad
 S_u\subseteq S_v\ \Longleftrightarrow\ v\in K u C_u .
 \tag{5}
\]
Indeed the preimage of $S$ in $H$ has normal Sylow subgroup $K$ and a complement by Schur--Zassenhaus. That complement and $\tau(S)$ are conjugate by $U$ in $\rho^{-1}(S)$. For inclusion, the lifts over $S_u$ supplied by $u$ and $v$ are complements in its preimage in $H$ and hence conjugate by $K$. This conjugacy is pointwise over $S_u$ since both lifts project bijectively and $K$ has trivial image. This gives the right side of (5), and the converse follows by conjugating. These uses of Schur--Zassenhaus involve only a normal $p$-subgroup, as in the elementary averaging proof in Section~\ref{graded}.

Keep $u$ only if it equals its reduction in $K u C_u$. Equal subgroups have the same centralizer and the same double orbit, so each retained subgroup has one code. Reducing may enlarge $S_u$ but cannot enlarge $S$. Consequently the retained codes have a unique maximum $u_*$ under (5). Strict inclusion uses (5) and the orders. The same alternating chain test recovers $u_*$, using chains of length bounded by $1+\log_2 |T|$. Now $|S|=|H\cap T_{u_*}|$.

For either $Z=H$ or $Z=X$, guess $r$ over $a$ and test $Z\cap rT_{u_*}\ne\varnothing$. If some $z\in Z$ projects to $at$, removing the unique lift of $t$ in $T_{u_*}$ on the right gives such an $r$. Conversely each valid $r$ gives such a $z$. All valid $r$, if any, form a single left orbit of the target kernel
\[
 K_Z=\{v\in U:vZ=Z\}.
\]
Indeed write $z=r t_*$ and $z'=r't_*'$ with $t_*,t_*'\in T_{u_*}$. The ratio of their projections belongs to $S$, hence $t_*^{-1}t_*'\in H$ by construction of $u_*$. Thus $r't_*\in Z$. Both $r't_*$ and $rt_*$ lie in the same orbit under right multiplication by $H$, so their left ratio $r'r^{-1}$ stabilizes $Z$ and lies in $U$. Conversely left multiplication by $K_Z$ preserves validity. Require $r\widehat a^{-1}$ to be reduced under left multiplication by $K_Z$, equivalently that its inverse is right reduced.

No extra hypothesis on the target kernel is necessary. In the outer sum guess $r$ and a strict nonempty chain of candidate subgroups of $U$, signed by the number of inclusions. For every generator $v$ of each candidate require
\[
 X\cap v r T_{u_*}\ne\varnothing
\]
in addition to the test at $r$, taking $Z=X$. For a valid $r$ this test is equivalent to $v\in K_X$ by the single-orbit assertion. Require $r\widehat a^{-1}$ left reduced under the first candidate. At fixed valid $r$ appending or deleting $K_X$ cancels every chain except its singleton. Invalid $r$ contribute zero. This supplies the test even when $X$ is empty. For $H$ use $K_H=K$. We have proved (1) and Theorem~\ref{matrix}(2) applies. $\square$

\subsection{Equations for a lifted product of field units}
For two additive diagrams first compare the types of all corresponding named groups. If they agree use the same cyclic models. Take $E$ to be the product of the automorphism groups in these models, $H$ the stabilizer of the source diagram and $X$ its transporters to the target diagram. Both membership tests are direct evaluations on the specified tables. The map $\rho$ is the product of the diagonal residue maps, and a set section is supplied by block diagonal lifts with entries in the standard residue range. Thus all the hypotheses of the lifting lemma except the section tests and the multiplicative lifts have already been checked.

For additive diagrams take one prime at a time. Use specified elements, homomorphisms and biadditive maps on the given named groups. For (4), absorb $u$ and $r$ into the source and target data by applying their known changes of basis. To test the extra centralizer order adjoin $ucu^{-1}$ as an endomorphism to be preserved, one block per named vertex. The only unknown change now belongs to $\tau(T)$.

Split $A$ into fields and each residue block into copies of its field factors. For each field $F$ take a free unramified lift over $\mathbb Z/p^a$ by lifting monic equations of a tower for $F$, compatibly by reduction from the largest length. Such a tower is obtained by adjoining basis elements successively, finding minimal polynomials by linear dependence. Lift the residue bases on the vertices. Each $z\in F$ has a unique representative $[z]$ solving $[z]^{|F|}=[z]$ by lifting one layer at a time, since the derivative is $-1$ modulo $p$. Uniqueness gives multiplicativity. Multiplication by the representatives on the field copies supplies $\tau$. 

On a table block with output length $b$ and input lengths $a_i$ put $d=\min(b,a_1,\ldots,a_j)$. Divide its coefficients by $p^{b-d}$ to read them modulo $p^d$, since they are killed by every input order. The resulting block is a tensor product of the indicated field lifts at length $d$, with inverse multipliers on dual factors by trace duality. The trace form is perfect since it is so modulo $p$. Split this tensor product by lifting the primitive idempotents of its residue algebra via $e^2-e=0$. Uniqueness preserves orthogonality and the sum, and lifting bases on each summand gives a basis by reduction modulo $p$. On each summand with residue field $F'$ the torus multiplier is the unique multiplicative lift of a monomial in the embedded field variables. Every element has a unique expansion $\sum_{i<d}p^i[z_i]$ by successive subtraction and division. Multiplication by the lift acts on each digit by that monomial. Thus equalities give zero-pattern tests and field monomial equations. All products have boundedly many factors here. It remains to solve and count these field equations.

We make the action convention explicit. For a map $F$ from vertices $i,j$ to a vertex $k$ the group element $g$ acts by
\[
    (gF)(x,y)=g_kF(g_i^{-1}x,g_j^{-1}y).
\]
Thus $X\cap rT_u$ is tested by comparing $u^{-1}$ applied to the source system with $u^{-1}r^{-1}$ applied to the target under the action of $\tau(T)$. Apply the same rule with the target equal to the source for $H$. To impose an extra commutator test the additional endomorphism is transported as part of the system. This reduction deals with any mixing of unequal orders induced by $u,r$ before the lifted torus, which preserves the length blocks, is used. The ground ring at length $d$ is $\mathbb Z/p^d$. Every component after idempotent splitting is free over that ring since lifting bases gives an invertible change of basis modulo $p$ and hence over the ring. Division of an element of $p$ times such a component by $p$ is interpreted at the next lower precision. The successive digits are therefore well defined. The procedure uses only products of at most three field dimensions, one for each of two inputs and one output. It has polynomial size in the table descriptions.

\subsection{Counting the monomial solutions without multiplicative generators}

The remaining equations concern field units and specified embeddings. For each prime power maximal for its prime among divisors of the field degrees over $k$, take that degree's subfield in the first available multiple degree, with lower powers nested by Frobenius fixed spaces. Tensor the coprime degree factors to model every needed degree with compatible inclusions. Identify presented fields with these models by splitting equal-degree tensor products, retaining each embedding's Frobenius offset as a power. For one prime dividing unit orders, take the largest occurring primary order $M$, in a field of degree $f$. The primary part of a unit of degree $e$ lies in the degree-$\gcd(e,f)$ intersection since its order divides $\gcd(q^e-1,q^f-1)$. Transport via the specified inclusions to degree $f$ by linear algebra. A variable of primary group size $m$ is represented by $y^{M/m}$ for $y$ in the order-$M$ group. This is onto with multiplicity $M/m$.

Reduce the exponent matrix modulo $M$ by invertible row and column operations. A nonzero entry of least valuation in the current rectangle divides every other entry, so it can clear its column and row. Apply the row operations multiplicatively to right sides. An equation of exponent $c$ with right side $b$ gives $\gcd(c,M)$ choices if $b^{M/\gcd(c,M)}=1$ and zero otherwise. Check zero rows and count free variables. Divide by the explicit substitution multiplicities and multiply over primes. All primary projections use Chinese remainder powers and the integer factors have polynomial bit lengths. This supplies (4).

To justify the simultaneous choices of models, for each rational prime $r$ occurring in a degree choose one field containing the maximal required degree $r^a$ subfield. Inside that field use the nested subfields of degrees $r^i$ through $r^a$. The tensor products for relatively prime degrees are fields and carry compatible inclusions for divisibility. No compositum of all degrees needs to be stored. A map of a degree-$e$ field into a degree-$f$ field with $e\mid f$ differs from the chosen inclusion by a Frobenius power on the domain. Its exponent can be found by testing the $e$ possibilities on a basis. When the primary part of a unit is transported to a common field, compute in the subfield of degree $\gcd(e,f)$, using the chosen inclusions and their inverses on their images. Every occurrence of Frobenius then becomes a known exponent. The rule applies to constants on the right as well as variables, with their own field degrees included among the candidates for the largest primary order.

For each prime component the row and column operations are invertible over $\mathbb Z/M$. A pivot of least valuation can be made a pure power of the prime by multiplication by a unit, and clears its column and row since it divides all remaining entries. The transformed system consists of independent power equations and zero rows. The multiplicative operations on constants use no discrete logarithms. After division by the explicit parametrization multiplicities the result is an integer at most $|T|$, whose bit length is polynomial. This proves the required counts and translated feasibility. The primary lifting argument now proves Theorem~\ref{additive}(2), completing the proofs of the group theorems. \hfill$\square$

\section{Consequences and limits}
Any of the total languages above belongs to $\mathrm{Mod}_m\mathrm P$ for each fixed $m\ge2$. Replace a negative sign by $m-1$ positive contributions, producing a count with residue zero or one. The exact gap also gives lowness for $\mathrm{PP}$ by~\cite{FFK}. For a promise test these conclusions apply on promised inputs, and oracle use must respect the same restriction.

\subsection{Checking the size of the signed expression}
We summarize the size argument at the level of the entire decision procedure. At each point the data passed to the next level are polynomial-length strings. Write $N$ for the original input length, and enlarge it by adding a constant for trivial inputs. An ordinary deterministic calculation with at most $N^d$ adaptive calls on arguments of length at most $N^d$ to routines with time and signed witness bounds $w$ gives a signed calculation with a polynomial overhead and at most $N^d w(N^d)$ additional private witness bits. This estimate applies also to each product of gap factors evaluated on a single branch. For the following list of dependencies, all exponents and the number of different kinds of substitution are absolute constants once the promises and test bounds are fixed.

\begin{enumerate}
\item Unique order and polynomial factorizations and finite-field linear algebra have no group dependencies. The candidate prime series uses independent tail word counts. The replay includes ordinary digit queries to that candidate and the just mentioned arithmetic. Chain selection in a generated solvable group then uses that one series. In a permutation group it uses a stabilizer table.
\item For field calculations at small characteristics, only the preceding abelian selector enters a test of a product of unit groups. For large characteristics the input on additive diagrams is supplied by the unramified lift and the monomial calculation, which has no call to the field comparison decision. The chain on the primary kernel, its centralizer test, the maximum over complements, and the final translate test in that order supply (1). A fixed-space flag projection may require one more such calculation, independently of its number of blocks.
\item In a local normal-chain sum, entries are checked by the explicit digit algorithm or by the field-section tests. When an outer large prime is used, the flags in its normalizer quotient use one additional representation or one additional algebra constraint. They use no second normalizer quotient. Thus a single bound works for all primes and all labels. The product over primes and the correction of Section~\ref{integer} each have polynomial expansion cost. Filtering a negative instance by the comparison decoration takes place within these same bounds.
\item In a group comparison with prescribed top and layer maps, the ambiguity group operations use only stored lists and coordinate data. After a lift the resulting group, its multiplication on encoded maps and the next affine equations have descriptions bounded in terms of $N$ alone. The list at one stage is computed from the list at the preceding stage by a computation with the fixed selectors in the first item. It is not represented as a procedure calling that preceding selector. The complete loop therefore forms a single transcript of polynomially many calls. The final external comparison test, matrix projection and permutation projection add a fixed number of substitutions.
\item In the Hall decomposition each prime supplies a diagram over explicit additive groups. The list of diagrams has polynomial length. The permutation test of the resulting labels supplies a single predicate on comparisons of the small subgroup. Insert this predicate just at the final external test of the preceding item. In particular the extension lift does not use a new copy of the whole solvable-group decision at any level.
\end{enumerate}

The arithmetic corrections use many possible labels, but each branch writes only one label per sum. Similarly only one chain of actual subgroups is specified per chain summation. The size of a straight-line word is the number of instructions with their operands, charging binary exponents. On invalid guesses all intermediate sizes, list lengths and instruction counts are cut off at the corresponding bounds. The earliest failed independent check annihilates the weight of the entire erroneous transcript. This gives polynomial witness and verification bounds for the original integer sum.

\subsection{Search and the ambient representation}
The general permutation-section theorem uses a membership test on complete isomorphisms and decides whether one passes. On the radical-free part a permutation selector actually recovers generators, but the matrix step for the radical gives only nonemptiness. Consequently our proof does not yield a general signed algorithm for recovering all automorphisms of an arbitrary permutation section.

The small-degree hypothesis on the nonabelian part is significant. Even an element of order $p$ forces a faithful permutation degree of at least $p$, while some nonsolvable groups containing such elements have encodings of length logarithmic in $p$. For instance $\operatorname{PSL}_2(p)$ for primes $p\ge5$ is simple and has such elements. A homomorphism with solvable kernel would embed it into the target permutation section, which forces degree at least $p$ by divisibility of the order. The construction therefore leaves open the full black-box problem.

\paragraph{Disclosure.}
The mathematical development and text were produced primarily with AI assistance. OpenAI Codex was used for proof development, drafting, literature searches and internal review. No formal verification or independent peer review is claimed.

\end{document}